\documentclass[aps,prl,reprint,amsmath,amssymb,nofootinbib,longbibliography]{revtex4-2}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[colorlinks=true,allcolors=blue,pdfauthor={Yangcheng Li},
pdftitle={Optimal Memory Bounds for Heralded Quantum Gate Programming}]{hyperref}
\newcommand{\C}{\mathbb C}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\bra{#1}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\U}{\mathrm U}

\begin{document}
\title{Optimal Memory Bounds for Heralded Quantum Gate Programming}
\author{Yangcheng Li}
\email{liyc@m.scnu.edu.cn}
\affiliation{School of Mathematical Sciences, South China Normal University, Guangzhou, China}
\date{December 18, 2026}
\newcommand{\cov}{\mathcal N}
\newcommand{\F}{\mathcal F}
\newcommand{\dist}{\mathsf d}
\newcommand{\dq}{D_{\rm q}}
\newcommand{\dc}{D_{\rm cl}}

\begin{abstract}
For universal programming of $d$-level gates at fixed $d$, the minimum program dimension scales as $(\eps+\sqrt{\delta})^{-(d^2-1)}$. Here $\eps$ bounds failure on the maximally mixed input and $\delta$ bounds conditional Choi infidelity. At zero infidelity we prove the scaling conjectured by Sedl\'ak, Bisio, and Ziman without assuming covariance. When $\delta>0$ and $\sqrt{\delta}=o(\eps^2)$, curvature raises the classical memory cost above the tangent estimate except at register dimensions realized by unital Jordan subalgebras of Hermitian $d\times d$ matrices.
\end{abstract}
\maketitle

A programmable quantum processor receives a program for a gate and applies the gate to independent data. Exact deterministic operation requires orthogonal programs for distinct unitary channels~\cite{NC}. A processor that can announce failure can implement a continuum of gates with finite memory~\cite{HBZ}. How fast must that memory grow as the failure probability tends to zero?

For a $d$-level system, Sedl\'ak, Bisio, and Ziman~\cite{SBZ} constructed a processor with program dimension of order $\eps^{-(d^2-1)}$ at failure probability $\eps$. They conjectured a matching lower bound for universal covariant processors. We prove this scaling even when the program can be prepared directly from a gate description and the processor need not be covariant.

For deterministic approximation, the optimal leading cost for universal gates~\cite{YRC} can also be attained by randomized classical programs. Hashimoto, Yoshida, and Murao~\cite{HYM} established matching leading costs on compact smooth gate manifolds without boundary. We allow arbitrary gate families and show how heralding separates the two costs. For universal gates we quantify the classical bits saved by each additional quantum level.

\emph{Programming model.}---A fixed completely positive trace-nonincreasing map $\mathcal S$ describes success. A program state $\rho_U$ on $\C^D$ specifies a target $U\in\mathrm{PU}(d)$, with $d\ge2$ and global phases identified. The dimension $D$ counts all gate-dependent information at the decoder, including correlated ancillas. We allow arbitrary encodings. State preparation and fixed hardware are free, and the hardware may depend on the gate family and tolerances.

Write $\mathcal S_U(X)=\mathcal S(X\otimes\rho_U)$, let $\ket\Phi=d^{-1/2}\sum_{a=1}^d\ket{a}\ket{a}$, and put $\ket U=(U\otimes I)\ket\Phi$. With
$J_U=(\mathcal S_U\otimes\id)(\proj\Phi)$ and $p_U=\Tr J_U$, require for every target
\begin{equation}
 p_U\ge 1-\eps,\qquad \bra U J_U\ket U\ge (1-\delta)p_U,
 \label{crit}
\end{equation}
where $0\le\eps<1$ and $0\le\delta\le1$. The first inequality tests success on the maximally mixed input. The second bounds the Choi infidelity conditioned on success. For $\delta=0$, positivity gives $J_U=p_U\proj U$, hence $\mathcal S_U(X)=p_U UXU^\dagger$ even with a reference. For $\delta>0$, success may depend on the input. The same memory scalings hold under the stronger test of input-independent success at least $1-\eps$ and conditional half diamond distance at most $\delta$ (Sec.~S3 of the Supplemental Material~\cite{SM}).

\emph{Optimal program dimension.}---Set $m=d^2-1$, $h=\sqrt\delta$, and $r=\eps+h$. For the full unitary group, as $r\downarrow0$ at fixed $d$, the minimum unrestricted program dimension satisfies
\begin{equation}
 \boxed{\dq(\mathrm{PU}(d),\eps,\delta)\asymp_d r^{-m}.}
 \label{full}
\end{equation}
Here $\asymp_d$ allows positive constant factors depending only on $d$. To see why the two errors enter differently, consider any nonempty gate family $\F$. Let $\cov(\F,r)$ count the fewest balls of radius $r$ centered in $\F$ that cover it, using the trace distance between pure Choi states,
\begin{equation}
 \dist(U,V)=\sqrt{1-|\Tr(U^\dagger V)/d|^2}.
 \label{distance}
\end{equation}
At radius zero we use cardinality, assigning infinity to infinite families. For unrestricted programs and for commuting (classical) programs, respectively, we obtain
\begin{align}
 \dq(\F,\eps,\delta)&\asymp_d\cov(\F,\eps+\sqrt\delta),\label{quant}\\
 \dc(\F,\eps,\delta)&\asymp_d\cov(\F,\sqrt\delta).\label{class}
\end{align}
Thus failure broadens the range of gates a quantum program can encode around one center. For classical programs only $h$ sets the resolution. Since $\mathrm{PU}(d)$ has real dimension $m$, its small balls have Haar volume of order $r^m$, giving Eq.~\eqref{full}.

For achievability, a local processor implements gates within $\eps/(4d)$ of its center exactly on success using $d^2$ program levels (Sec.~S1). Alternatively, classical interpolation~\cite{HYM} achieves resolution of order $h$. The larger radius is within a dimension-dependent factor of $r$. For the classical converse, simultaneous diagonalization gives each target a classical component with positive success and conditional infidelity at most $\delta$. Targets sharing that component are at distance at most $2h$~\cite{FvdG}.

\emph{Why failure enters linearly.}---Discarding the success flag~\cite{KPG} and applying deterministic bounds~\cite{YRC,HYM} would give only half the desired exponent at $\delta=0$. We instead track the weight lost on failure directly in a Gram matrix.

Decompose a finite ensemble into pure programs $v_i$ with weights $\mu_i$ and targets $U_i$. On two data registers with maximally mixed individual marginals and a spectator, compare vectors $x_i$ and $y_i=(U_i^\dagger\otimes U_i\otimes I)x_i$. Applying the success contraction to the second register of $x_i$ or the first of $y_i$ gives identical ideal contributions. In each case the contraction reduces the weighted Gram matrix by a positive matrix of trace at most $\eps$. The error amplitudes have root mean square at most $h$. Thus the Gram matrices of $\sqrt{\mu_i}v_i\otimes x_i$ and their $y_i$ counterparts differ in half trace norm by at most $\eps+2h$.

Repeating the comparison on $N$ pairs costs at most $N(\eps+2h)$. We compare auxiliary probes without reusing a physical program. The contraction and trace estimates are derived in End Matter A. With a common initial probe the Gram matrix has rank at most $D$. A probe resolving a separated gate list makes the final operator norm at most a constant divided by the list size for $N$ of order $1/r$ (Sec.~S1). Testing on the initial support proves Eq.~\eqref{quant}. For the full group a symmetry-adapted probe~\cite{YRC} gives, for every integer $N\ge1$,
\begin{equation}
 D\ge [1-N(\eps+2\sqrt\delta)]_+R_N .
 \label{main}
\end{equation}

In Eq.~\eqref{main}, $N$ counts probe pairs in a comparison of Gram matrices. The decoder receives one program. In the construction of Sedl\'ak, Bisio, and Ziman~\cite{SBZ}, $N$ counts queries used to prepare a program of dimension $R_N$ for one retrieval with success probability $p_N$,
\begin{equation}
 R_N=\binom{N+m}{m},\qquad p_N=\frac{N}{N+m}.
 \label{sbz}
\end{equation}

At $\delta=0$, taking $N=\lfloor1/(2\eps)\rfloor$ in Eq.~\eqref{main} gives $D\ge R_N/2$ for small $\eps$. Taking $N=\lceil m(1-\eps)/\eps\rceil$ in Eq.~\eqref{sbz} gives the matching upper bound in order. This fixes the conjectured exponent $m$ and leaves the optimal prefactor open.

\emph{How much memory must remain quantum?}---Suppose a classical address $j$ selects a program register with $k$ levels,
\[
 \rho_U=\bigoplus_{j=1}^L p_{j|U}\rho_{j,U},\qquad
 \rho_{j,U}\ \text{a state on }\C^k .
\]
The probabilities $p_{j|U}$ sum to one. We test accuracy after averaging over the address. The total dimension is $Lk$, with $\lceil\log_2 L\rceil$ classical bits. Let $L_k$ be the minimum number of addresses for the full group. For four-level gates at $h=r^3$, increasing $k$ from nine to ten saves three times as many classical bits to leading order as increasing it from ten to eleven (Fig.~\ref{fig:exchange}). Why is the tenth level more valuable?

\begin{figure*}[t]
\centering
\begin{tikzpicture}[x=1bp,y=1bp,font=\sffamily\footnotesize]
\definecolor{ink}{HTML}{16344B}
\definecolor{sea}{HTML}{00776E}
\definecolor{rust}{HTML}{B74615}
\definecolor{slate}{HTML}{526B86}
\definecolor{rulegray}{HTML}{CFD9DF}
\begin{scope}[text=ink]
\node[anchor=west,font=\sffamily\bfseries\small] at (0,124) {(a) Local geometry};
\node[anchor=west,font=\sffamily\bfseries\small] at (155,124) {(b) Curvature cost};
\node[anchor=west,font=\sffamily\bfseries\small] at (337,124) {(c) Saving per level};
\fill[sea!12] (4,36) rectangle (141,58);
\draw[sea,densely dashed] (4,58)--(141,58) (4,36)--(141,36);
\draw[slate] (4,47)--(141,47);
\draw[ink,very thick] (10,94) .. controls (51,31.33) and (93,31.33) .. (134,94);
\fill[ink] (72,47) circle (2bp);
\node[anchor=west] at (19,103) {Gate manifold};
\draw[<->,rust,thick] (125,48)--(125,80);
\node[rust] at (105,87) {$O(r^2)$};
\draw[<->,sea] (17,47)--(17,58);
\node[sea] at (24,53) {$h$};
\draw[<->] (72,27)--(125,27);
\node[fill=white,inner sep=1bp] at (98,27) {$r$};
\node at (72,6) {Tangent plane and tolerance};
\node at (239,103) {$E_k(3)-(47-2k)$};
\node at (415,103) {$E_k(3)-E_{k+1}(3)$};
\foreach \off/\dy/\top in {173/60/1,354/20/3}{
\begin{scope}[shift={(\off,29)}]
\foreach \i in {0,...,\top}{
\draw[rulegray] (0,\i*\dy)--(143,\i*\dy);
\node[anchor=east] at (-1,\i*\dy) {\i};}
\draw[ink] (0,0)--(143,0);
\end{scope}}
\foreach \k/\c in {8/0,9/1,10/0,11/1}{
\pgfmathsetmacro{\xx}{187+38*(\k-8)}
\node at (\xx,17) {\k};
\ifnum\c=0
\draw[sea,fill=white,thick] (\xx,29) circle (3bp);
\else
\draw[slate,thick] (\xx,29)--(\xx,29+60*\c);
\fill[ink] (\xx,29+60*\c) circle (2.7bp);
\fi}
\foreach \k/\sv/\col in {8/1/rust,9/3/sea,10/1/rust}{
\pgfmathsetmacro{\xx}{378+47*(\k-8)}
\fill[\col] (\xx-12,29) rectangle (\xx+12,29+20*\sv);
\node at (\xx,17) {\k};}
\draw[ink,densely dashed,thick] (354,69)--(497,69);
\node at (244,3) {Quantum dimension $k$};
\node at (425,3) {Initial $k$ before $k\to k+1$};
\end{scope}
\end{tikzpicture}
\caption{How curvature changes the value of a quantum level. (a) In a schematic normal section, the gate manifold bends away from the tangent plane by $O(r^2)$ over a distance $r$. The shaded band has half-width $h$. (b,c) Four-level gates at $h=r^3$, in units of $\log_2(1/r)$ to leading order. Open circles mark zero excess over the first-order cost $(k-1)+3(16-k)=47-2k$. The dashed line shows the predicted saving of two units. Entering $k=10$ saves three units and leaving it saves one [Eq.~\eqref{nearest} and Sec.~S7].}
\label{fig:exchange}
\end{figure*}

\emph{Exchange law.}---For $h>0$ take $h=r^a$ with fixed $a\ge1$. At fixed $d$ and $1\le k\le d^2$, define the leading classical cost as $r\downarrow0$ by
\begin{equation}
 \log_2 L_k=[E_k(a)+o(1)]\log_2(1/r).
\end{equation}
Section S12 proves that the limit exists. One added level takes $k$ to $k+1$, increasing coherent capacity by $\log_2(1+1/k)$ qubits. For every $1\le k<d^2$ the saving per added level satisfies
\begin{equation}
 \boxed{\min\{a-1,1\}\le E_k-E_{k+1}\le a-1+(a-2)_+.}
 \label{law}
\end{equation}
Here $x_+=\max(x,0)$. For $1\le a\le2$ both bounds coincide. Each added level saves $\log_2(r/h)$ bits to leading order. For $a>2$ the savings range from one to $2a-3$ units of $\log_2(1/r)$. Both extremes occur already for qutrits, at $k=6$ and $8$, respectively.

\emph{Geometry of a single address.}---Two constraints govern the gates accessible at one address. Equation~\eqref{quant} limits their range, while the program dimension limits the matrix amplitudes available within that range. Use $|A|^2=\Tr(A^\dagger A)/d$. A \emph{piece} consists of gates in a ball of radius $r$ whose matrices lie within $h$ of a common complex linear $k$-plane. Writing $M$ for the minimum number of pieces covering the group, we have
\begin{equation}
 L_k\asymp_d M .\label{tube}
\end{equation}
For the converse, refine each mixed block into pure components. For a given target, sample a label and pure component with weights conditioned on success. Writing $s$ for component success, the mean failure under this sampling is $1-\mathbb E_{\rm prior}s^2/\mathbb E_{\rm prior}s\le\eps$. Mean conditional infidelity is at most $\delta$. A zero mean enforces zero loss on the sampled support. By Markov's inequality and a union bound some component has failure at most $3\eps$ and infidelity at most $3\delta$. Assign the target to one such label. Applying Eq.~\eqref{quant} to each label covers its assigned targets by $O_d(1)$ balls of radius $O(r)$. The completely positive map from that block to the successful Choi operator admits a representation with at most $d^2k$ Kraus matrices. At least one nonzero Kraus output on the component, normalized, has squared overlap at least $1-3\delta$ with the target. For a fixed Kraus matrix its range is independent of the target. This range, extended to dimension $k$ if necessary, supplies a plane to accuracy $\sqrt3 h$. Intersecting the resulting balls and tubes costs only a bounded number of pieces per address.

To construct a processor from a piece, use classical interpolation if $h\ge c_d\eps$ for a small fixed $c_d>0$. Otherwise a coherent correction is needed. Projecting a unitary onto a plane can bias the channel at first order and make success input dependent. We randomize the first column of a local processor. If $P$ projects onto the plane, the missing amplitude $(1-P)U$ has size $O_d(h)$. Encode it by a finite random displacement of the first basis matrix, with the required mean and equal variances in all real matrix coordinates. The resulting averaged map is proportional to
\[
 X\mapsto UXU^\dagger+\lambda\Tr(X)I/d,\qquad
 0\le\lambda\le h^2 .
\]
The common normalization preserves the cancellation of first-order errors. Taking the trace shows that success is input independent. This uses only a bounded number of labels, also absorbing constant changes of the radii (Sec.~S5).

\emph{Where curvature enters.}---Write $q=d^2-k$. The first-order address cost $B$ and the scale $F$ of the curvature correction are
\begin{equation}
 B=r^{-(k-1)}h^{-q},\qquad F=\max\{1,r^2/h\}.
 \label{hybrid}
\end{equation}
In a ball translated to the identity, write $U=e^{iX}$ with $X$ Hermitian of size $O_d(r)$. The expansion
\begin{equation}
 U=I+iX-\tfrac12 X^2+O_d(r^3)
 \label{rotation}
\end{equation}
separates a tangent displacement of order $r$ from a quadratic displacement of order $r^2$. When $h\ge r^2$, the allowed width absorbs the quadratic term up to constants. For $h\ll r^2$, even a plane that contains the tangent directions may miss their rotations.
 
The $q$ complex normal constraints restrict at least $q$ real coordinates at scale $h$, since the complex span of the Hermitian generators is the entire matrix space. The remaining $k-1$ projective directions have width at most $O_d(r)$. Conversely, for traceless Hermitian unit normals $H$ the imaginary part of $\Tr(HU)/\Tr U$ varies by $O_d(r)$ and its real part by only $O_d(r^2)$. Gridding both parts at scale $h$ gives (Sec.~S6)
\begin{equation}
 B\lesssim_d L_k\lesssim_d BF^q .
 \label{sandwich}
\end{equation}

To remove one level from a $(k+1)$-plane, choose such an $H$ with appreciable overlap with a traceless direction in the plane. Fixing the rounded complex ratio cuts the plane down by one dimension at a cost of $O_d((r/h)F)$ addresses per piece.

In the other direction choose $H$ with a component normal to a $k$-plane. Translate its piece by $e^{itH}$. Because
\[
 e^{itH}U=U+itH+O_d(|t|r+t^2),
\]
one extra direction accommodates all translates up to $|t|\le\min(r,h/r)$. Steps of a sufficiently large constant times $h$ separate them. The supremal Haar volume thus grows by at least a constant times $(r/h)/F$. Random translates of a near-maximal piece cover the group at a logarithmic overhead in the number of addresses. Together these arguments give
\[
 \frac{r/h}{F[1+\log(1/h)]}\lesssim_d
 \frac{L_k}{L_{k+1}}\lesssim_d (r/h)F .
\]
Taking logarithms proves Eq.~\eqref{law} (End Matter B and Secs.~S11 and S12).

\emph{Why Jordan algebras appear.}---A plane that contains both $iX$ and $X^2$ can encode the first two changes in Eq.~\eqref{rotation}. A single closure condition handles every higher order as well. Let $J$ be a real linear space of Hermitian matrices containing $I$. If $X^2\in J$ for every $X\in J$, polarization gives closure under the Jordan product $(XY+YX)/2$. All powers of each generator then belong to $J$, so
\[
 X\in J\quad\Longrightarrow\quad e^{iX}\in J+iJ .
\]
This is why closure under commutators is unnecessary. The processor must encode each rotation individually. It need never compose two programmed gates. For example, real symmetric generators produce complex symmetric gates, although products of these gates need not be symmetric.

When $\dim J=k$ the local coordinates $e^{iY}e^{iX}$ with $Y\perp J$ and $X\in J$ traceless allow an $h$ grid in $Y$ and an $r$ grid in $X$. For a fixed rounded $Y_*$, replacing $Y$ by $Y_*$ moves a gate by $O_d(h)$ and places the entire rounded slice in $e^{iY_*}(J+iJ)$. This achieves $B$.

Could a different plane at each precision achieve the same cost? At a limiting plane of minimum differential rank $q$, the unconstrained Hermitian directions, including phase, form a space $J$ containing $I$. After fixing the $q$ first-order outputs, the remaining normal Hessians measure the components of $X^2$ outside $J$. If no Jordan space of this dimension exists, at least one such component reduces the accessible volume. Sections S6 and S8 give a uniform loss of a factor $F$ even as the plane varies. Higher differential rank already costs a factor $r/h$.

Let $\mathcal J_d$ be the set of real dimensions of unital Jordan subalgebras of Hermitian $d\times d$ matrices and put $\Delta_k=\min_{j\in\mathcal J_d}|j-k|$. Then
\begin{align}
 F^{{\bf1}_{k\notin\mathcal J_d}}&\lesssim_d L_k/B\lesssim_d F^{\Delta_k},\label{nearest}\\
 \max_{1\le k\le d^2} L_k/B&\asymp_d F^{d-2}.\label{worst}
\end{align}

The upper bound in Eq.~\eqref{nearest} follows by removing levels from a larger Jordan space or adding directions of width $h/r$ to a smaller one when $h<r^2$. At $k=d^2-d+1$ unitarity removes one of $d-1$ quadratic constraints, leaving the worst-case cost $F^{d-2}$ relative to $B$ (Secs.~S9, S10, and S11).

The bounds coincide whenever $\Delta_k\le1$. This explains the asymmetry in Fig.~\ref{fig:exchange}. Real symmetric $4\times4$ matrices form a ten-dimensional space containing $I$ and closed under squares. Neither nine nor eleven occurs for such a space on four levels (Sec.~S7). At $h=r^3$ the corresponding exponents are $E_9=30$, $E_{10}=27$, and $E_{11}=26$. Indeed, $\Delta_9=\Delta_{11}=1$ and $\Delta_{10}=0$. The step to ten levels removes the extra cost of curvature. The step to eleven restores it.

For $a>2$, $L_k\asymp_d B$ precisely when $k\in\mathcal J_d$. Equation~\eqref{worst} also bounds the correction to the leading exponent by $(d-2)(a-2)$. Thus, taking the precision limit first, $E_k/d^2\to\rho+(1-\rho)a$ if $k/d^2\to\rho$.

\emph{Exact programming on success.}---The limit $h=0$ has a sharp threshold. For $0<\eps<1$ the full group obeys
\begin{equation}
 L_k<\infty\quad\Longleftrightarrow\quad k\ge d^2 .
 \label{threshold}
\end{equation}

Each pure component with positive success must produce the target Choi ray. For one address a Stinespring map sends the corresponding program vectors to $\ket U\otimes a_U$ with $a_U\ne0$. Linearly independent unitary matrices give linearly independent output vectors, so the gates at each address span at most $k$ matrix dimensions. Analyticity and the full span of unitaries exclude a finite cover by proper subspaces (Sec.~S2). The local construction in Sec.~S1 attains the threshold with finitely many centers.

\emph{Discussion.}---The total memory cost counts how many neighborhoods of gates the processor must distinguish. The quantum share determines which rotations fit within each neighborhood. At finite precision a longer address can compensate for missing quantum levels, but once the tolerance resolves curvature, the price depends on closure under squares. For a restricted gate family the available generators may span only part of the Hermitian space. Which families retain the same transition, and what replaces the Jordan dimension criterion there?

\emph{AI Use Disclosure.}---At the author's direction, ChatGPT (OpenAI) assisted with mathematical derivations, proof checks, literature searches, drafting, revision and the code for Fig.~\ref{fig:exchange}. The checks included finite-dimensional calculations and numerical tests of the Gram inequality.

\emph{Data availability.}---All results follow from the derivations in the text. No external datasets are required.

\clearpage
\section*{End Matter}
\subsection*{A. Why failure enters linearly}
\emph{Computational checks.}---AI-assisted calculations tested the dimension identity~\eqref{rank} for $2\le d\le7$ and $1\le N\le20$ and the comparison~\eqref{pair} on finite ensembles. The proofs below are analytic.
\emph{A comparison on two data registers.}---Choose a finite list of targets with probabilities. Split each label according to a pure-state decomposition of its program, retaining the same target and multiplying the probabilities. Index the refined list by $i$, with probabilities $\mu_i$, targets $U_i$, and unit program vectors $v_i$. This is a decomposition of an ensemble in the original $D$-dimensional space. No purification register is counted or used.

Write $\mathcal S(B)=\Tr_E(ABA^\dagger)$, where the same $A:\C^d\otimes\C^D\to\C^d\otimes E$ satisfies $A^\dagger A\le I$ for the entire list. Set $A_i z=A(z\otimes v_i)$. Orthogonally projecting $(A_i\otimes I)\ket\Phi$ onto $\ket{U_i}\otimes E$, with factors reordered, gives
\begin{equation}
 A_i=U_i\otimes a_i+L_i,\qquad s_i=\|A_i\|_2^2/d.
\end{equation}
Here $U_i\otimes a_i$ maps $z$ to $U_i z\otimes a_i$ and $\|\cdot\|_2$ is the Hilbert--Schmidt norm. The squared projection length is $\|a_i\|^2$, the unnormalized Choi overlap for that component. Both overlap and success are linear in the program. Consequently,
\begin{align}
 \sum_i\mu_i(1-s_i)&\le\eps,\nonumber\\
 \sum_i\mu_i\|L_i\|_2^2/d
 &=\sum_i\mu_i(s_i-\|a_i\|^2)\le\delta\sum_i\mu_i s_i\le\delta .
 \label{loss}
\end{align}
A pure component need not satisfy either threshold separately.

Take unit vectors $x_i$ on two data registers and an arbitrary spectator. Each data register separately must have marginal $I/d$ for each $i$. Define
\begin{align}
 y_i&=(U_i^\dagger\otimes U_i\otimes I)x_i,\nonumber\\
 G(x)_{ij}&=\sqrt{\mu_i\mu_j}\,\langle v_i,v_j\rangle
                         \langle x_i,x_j\rangle .
\end{align}
Inner products are linear in their second argument. Both weighted Gram matrices have trace one. We claim that
\begin{equation}
 \tfrac12\|G(x)-G(y)\|_1\le\eps+2\sqrt\delta .
 \label{pair}
\end{equation}

Apply $A$ to the program and the second register of $x_i$, or to the program and the first register of $y_i$. The ideal parts coincide, since, suppressing the spectator,
\begin{equation}
 (I\otimes U_i)x_i\otimes a_i
       =(U_i\otimes I)y_i\otimes a_i .
 \label{match}
\end{equation}
This identity only specifies two families of vectors. The processor never has to invert an unknown gate.

Let $X$ and $Y$ have the respective success vectors as columns, each weighted by $\sqrt{\mu_i}$, and let $Z$ have the common ideal columns with the same weights. Their Hilbert--Schmidt norms are at most one. For any map $L$ on one of the tested registers, $\|(L\otimes I)x_i\|^2=\Tr(L^\dagger L)/d$ by the marginal condition, irrespective of correlations with the spectator. The same holds for $y_i$, since each local unitary preserves the maximally mixed marginal. Hence by Eq.~\eqref{loss},
\begin{equation}
 \|X-Z\|_2^2=\|Y-Z\|_2^2
              =\sum_i\mu_i\|L_i\|_2^2/d\le\delta .
\end{equation}
Hence $\|X^\dagger X-Z^\dagger Z\|_1\le
(\|X\|_2+\|Z\|_2)\|X-Z\|_2\le2\sqrt\delta$, and likewise for $Y$.

Crucially, the contraction in each comparison is common to all columns. If $B$ collects the weighted input columns and $K$ is the corresponding contraction, the lost Gram matrix is $B^\dagger(I-K^\dagger K)B\ge0$. Thus
\begin{equation}
 G(x)-X^\dagger X\ge0,\qquad G(y)-Y^\dagger Y\ge0 .
\end{equation}
Each difference has trace $\sum_i\mu_i(1-s_i)\le\eps$. Adding the two trace losses and the two approximation bounds proves Eq.~\eqref{pair}. For exact success $X=Y$, even when the environment depends on the program. This is where access to the success branch changes the memory exponent.

\emph{From a probe to a memory bound.}---Let $\psi$ be any pure probe on $N$ data registers and a reference with each data marginal $I/d$. Write $\psi_U=(U^{\otimes N}\otimes I)\psi$ and
\begin{equation}
 \Omega=\sum_i\mu_i\proj{\psi_{U_i}},\qquad
 \eta=\eps+2\sqrt\delta .
\end{equation}
Splitting program labels leaves $\Omega$ unchanged. We claim
\begin{equation}
 D\|\Omega\|_\infty\ge 1-N\eta.
 \label{probe}
\end{equation}
Prepare $N$ pairs of data registers. The second registers carry $\psi$ with its reference. Each first register is maximally entangled with a fresh reference, independently of the others. Initially all labels have the same probe, so the initial matrix $G_0$ is the weighted Gram matrix of the programs and has rank at most $D$.

At step $k$ and for every label $i$, replace pair $k$ by its image under $U_i^\dagger\otimes U_i$. The other registers and references serve as spectators. The first registers with their references remain in a product state with the second group and its reference for each label. Every single-register marginal stays maximally mixed. Equation~\eqref{pair} and the triangle inequality yield
\begin{equation}
 \tfrac12\|G_0-G_N\|_1\le N(\eps+2\sqrt\delta).
 \label{tel}
\end{equation}
These $N$ steps compare matrices constructed from the same programs. They assume neither $N$ physical uses of a program nor a recovery map for it.

The weighted Gram matrix $H$ of the $\psi_{U_i}$ has the same nonzero spectrum as $\Omega$. Since the first and second groups factor for each label, $G_N=H\circ C$, where $C$ is the unweighted Gram matrix of the programs tensored with the final first group and its references. Entrywise multiplication by $C$ is positive and unital, so $G_N\le\|\Omega\|_\infty I$. For the support projection $P$ of $G_0$ this gives
\[
 1-D\|\Omega\|_\infty\le\Tr[P(G_0-G_N)]
 \le \tfrac12\|G_0-G_N\|_1,
\]
where the last step uses equal traces. This proves Eq.~\eqref{probe}.

\emph{A sharper bound for the full group.}---To obtain Eq.~\eqref{main} use the probe of Ref.~\cite{YRC}, Supplemental Material, Eqs.~(A19)--(A25).
On $N$ data registers take a single copy of each inequivalent irreducible space $V_\lambda$ of $U^{\otimes N}$, fixing one multiplicity vector per space. Write $d_\lambda=\dim V_\lambda$. Schur--Weyl duality~\cite{FH} gives
\begin{equation}
 R_N=\sum_\lambda d_\lambda^2
     =\dim\operatorname{Sym}^N(\C^d\otimes\C^d)
     =\binom{N+m}{m}.
 \label{rank}
\end{equation}
Indeed, on two copies of the tensor power, invariance under simultaneous permutations pairs equal permutation irreducibles once and unequal ones zero times.

Use mutually orthogonal reference spaces of dimensions $d_\lambda$. Entangle each with its matching $V_\lambda$ in a normalized maximally entangled vector $\Phi_\lambda$, and set
\begin{equation}
 \psi=\bigoplus_\lambda\frac{d_\lambda}{\sqrt{R_N}}\Phi_\lambda,
 \qquad \psi_U=(U^{\otimes N}\otimes I)\psi .
\end{equation}
The reduced state on the data commutes with every $U^{\otimes N}$. Tracing out all but any one register therefore gives $I/d$. Haar averaging removes the off-diagonal blocks between inequivalent representations. In each diagonal block it replaces the normalized entangled projector by $I/d_\lambda^2$. The chosen weights give
\begin{equation}
 \int \proj{\psi_U}\,dU=\Pi_N/R_N ,
 \label{twirl}
\end{equation}
where $\Pi_N$ projects onto the direct sum of the matched data--reference tensor products. Its rank is $R_N$.

The orbit of projectors is compact. Its average belongs to its convex hull, so a finite weighted list of gates realizes Eq.~\eqref{twirl} exactly. Choose this list before selecting the programs. Splitting a program into pure components leaves the identity unchanged. No integration of the encoding is required.

Equation~\eqref{probe} now gives Eq.~\eqref{main}. The analogous construction for arbitrary gate lists is in Sec.~S1.

\subsection*{B. Exchanging one level}
Write $V_k$ for the supremal normalized Haar volume of a ball of radius $r$ intersected with the $h$ neighborhood of a complex $k$-plane. Fixed changes of the radii cost bounded factors by the subdivision in Sec.~S5. Then
\[
 V_k^{-1}\lesssim_d L_k\lesssim_d
 V_k^{-1}[1+\log(1/h)].
\]
The lower bound follows by volume. For the upper bound, take independent Haar translates of a piece of volume at least $V_k/2$. After $N$ translates the probability of missing some point of an $h$-net of size $O_d(h^{-m})$ is at most $C_d h^{-m}\exp(-NV_k/2)$. Enlarge both radii by constant factors to cover the group. Put $A_0=r/h$ and use $\langle X,Y\rangle=\Tr(X^\dagger Y)/d$.

\emph{Removing one quantum level.} Translate a piece centered at $I$ with plane $P$ of dimension $k+1$. Take a unit $X\in P$ orthogonal to $I$, and a unit traceless Hermitian $H$ with $|\langle H,X\rangle|\ge1/\sqrt2$ by Hermitian decomposition. Round $\langle H,U\rangle/\langle I,U\rangle$ to a mesh of order $h$. Its real and imaginary ranges cost $O_d(F)$ and $O_d(A_0)$ grid values by Sec.~S6. At a rounded value $z$, intersect $P$ with the kernel of $Y\mapsto\langle H,Y\rangle-z\langle I,Y\rangle$. On $X$ the functional has modulus at least $1/\sqrt2$, so correcting the projection of $U$ along $X$ costs $O_d(h)$ and the intersection has dimension $k$. This proves the upper ratio by Sec.~S5.

\emph{Adding one level.} In a nonempty radius-$r$ piece at $I$ with plane $P$ of dimension $k$, choose a unit normal $D$ and unit Hermitian $H$ with $|\langle D,H\rangle|\ge1/\sqrt2$. Translate the piece by $e^{itH}$ for $|t|\le\min(r,h/r)$. Every translate lies within $O_d(h)$ of $P+\C H$, by expanding $e^{itH}U=U+itH+O_d(|t|r+t^2)$ with phases aligned to $I$. If two translates intersect, the corresponding original gates satisfy $U'=e^{i(t-t')H}U$ up to phase. Testing against $D$ gives $|t-t'|/\sqrt2\le2h+O_d(r|t-t'|)$, since the normal residual ignores phases. Hence $\gtrsim_d A_0/F$ translates can be made disjoint in one enlarged piece. Refinement implies $V_{k+1}\gtrsim_d(A_0/F)V_k$. The volume comparison above gives the lower ratio.

Taking logs gives Eq.~\eqref{law} since $\log F=(a-2)_+\log(1/r)$ and $\log[1+\log(1/h)]=o(\log(1/r))$ for fixed $a$. The existence of the individual exponents is proved separately in Sec.~S12.

\onecolumngrid
\clearpage
\pdfbookmark[0]{Supplemental Material}{supplement}
\begin{center}
{\large\bfseries Supplemental Material for\\ Optimal Memory Bounds for Heralded Quantum Gate Programming}\\[6pt]
Yangcheng Li
\end{center}
\setcounter{equation}{0}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\theHequation}{S.\arabic{equation}}

\noindent Unprefixed equation numbers refer to the Letter and its End Matter. The bibliography is shared. Follow the linked sections in each row to trace a result from the Letter to its proof.\par\medskip
\begin{center}
\renewcommand{\arraystretch}{1.2}
\small\begin{tabular}{@{}lll@{}}
\hline
Result & Main argument & Proof route\\ \hline
Optimal dimension, Eqs.~\eqref{full}--\eqref{class} & Gram matrices and coverings & End Matter A, \hyperlink{proof1}{S1}, \hyperlink{proof3}{S3}, \hyperlink{proof4}{S4}\\
Exact threshold, Eq.~\eqref{threshold} & Matrix spans & \hyperlink{proof1}{S1}, \hyperlink{proof2}{S2}\\
Single address, Eq.~\eqref{tube} & Randomized interpolation & \hyperlink{proof3}{S3}, \hyperlink{proof5}{S5}\\
Exchange law, Eq.~\eqref{law} & Volume comparison and slicing & End Matter B, \hyperlink{proof5}{S5}, \hyperlink{proof11}{S11}, \hyperlink{proof12}{S12}\\
Jordan criterion, Eq.~\eqref{nearest} & Squares and normal Hessians & \hyperlink{proof6}{S6}, \hyperlink{proof7}{S7}, \hyperlink{proof8}{S8}, \hyperlink{proof9}{S9}, \hyperlink{proof11}{S11}\\
Worst curvature cost, Eq.~\eqref{worst} & Hessian ranks and unitarity & \hyperlink{proof9}{S9}, \hyperlink{proof10}{S10}, \hyperlink{proof11}{S11}\\
General exponents & Semialgebraic volume estimates & \hyperlink{proof12}{S12}\\ \hline
\end{tabular}
\end{center}

\pdfbookmark[1]{I. Program dimension and accuracy}{part1}
\hypertarget{proof1}{}\section*{S1. Covering bounds for arbitrary families}
\emph{Geometry at a fixed resolution.}---The map $U\mapsto\proj U$ embeds our metric, up to a constant, into the Euclidean space of Hermitian $d^2\times d^2$ matrices with Hilbert--Schmidt norm. Write $b=d^4$. By disjoint Euclidean balls of radius $r/2$, an $r$-separated set (distances $>r$) has at most $(1+2L)^b$ points in a ball of radius $Lr$. A maximal separated set is a cover at the same radius. Consequently, multiplying a positive covering radius by any fixed factor depending only on $d$ changes the count by at most a constant depending only on $d$, even for nonclosed sets.

\emph{Exact gates near one center.}---Fix $0<\eps<1$, $t=\eps/2$. Suppose the targets near $V$ lie in a complex matrix subspace of dimension $k$ containing $V$. Choose a basis $B_0=V,\ldots,B_{k-1}$ orthonormal for $\Tr(B_i^\dagger B_j)/d$. Completing to a full basis shows $\sum_{j>0}B_jB_j^\dagger\le(d^2-1)I$, since the full sum is basis independent and equals $d^2 I$ for scaled matrix units. A success operator on data and program has row blocks
\begin{equation}
 K_0=\sqrt{1-t}\,V,\qquad K_j=\sqrt{t/m}\,B_j\quad(j>0).
\end{equation}
The row is a contraction since $\sum_j K_jK_j^\dagger\le I$. For $U=\sum_j u_j B_j$ with $\dist(U,V)\le\eps/(4d)$, feed the normalized vector proportional to
\begin{equation}
 w=\frac{u_0\ket0}{\sqrt{1-t}}+
        \sqrt{m/t}\sum_{j>0}u_j\ket j .
\end{equation}
The row on $w$ acts as $U$. Since $\sum_{j>0}|u_j|^2=\dist(U,V)^2$,
\begin{equation}
 \|w\|^2\le(1-\eps/2)^{-1}+\eps/8\le(1-\eps)^{-1}.
\end{equation}
The success probability $1/\|w\|^2$ is independent of input. A classical index selects the center and its row. With $k=d^2$ this covers every gate set, using only $\cov(\F,\eps/(4d))$ labels.

\emph{Classical programs.}---A $\sqrt\delta$-cover suffices for Eq.~\eqref{crit} by applying the center. Interpolating ambient gates~\cite{HYM} gives the same order for diamond error. Conversely, after simultaneous diagonalization each target has a basis label with conditional infidelity at most $\delta$. Targets sharing such a label lie within $2\sqrt\delta$ of one another by the trace distance bound~\cite{FvdG}. This proves Eq.~\eqref{class} (details in Sec.~S3). Choosing the better of the classical and exact constructions gives the upper bound in Eq.~\eqref{quant}.

On any compact smooth embedded $\nu$-dimensional family $\cov(\F,r)\asymp_{\F}r^{-\nu}$ by local coordinates. Indeed $\dist(I,e^{iX})^2=\Tr(X^2)/d+O_d(\|X\|_2^4)$ for small traceless Hermitian $X$. Taking $\nu=m$ and $\delta=0$ gives the conjectured power from Eq.~\eqref{quant}.

\emph{Scope of the converse.} The resource minimized here is program dimension at a specified operating point. In particular Ref.~\cite{SBZ} supplies the covariant upper bound, and Eq.~\eqref{main} applies to its entire comparison class. At $\delta=0$ choose $N=\lfloor m/[(m+1)\eps]\rfloor$ in the latter inequality. Since $R_N\sim N^m/m!$, we obtain
\[
 \frac{m^m}{m!(m+1)^{m+1}}\le
 \liminf_{\eps\downarrow0}\eps^m\dq(\mathrm{PU}(d),\eps,0)
 \le\limsup_{\eps\downarrow0}\eps^m\dq(\mathrm{PU}(d),\eps,0)
 \le \frac{m^m}{m!}.
\]
For the upper bound take $\lceil m(1-\eps)/\eps\rceil$ queries in Eq.~\eqref{sbz}. This identifies the power in the conjecture without identifying the best prefactor. The finite-$N$ converse in End Matter A does not treat $N$ as a resource available to the decoder.

The program dimension conjecture is stated in the discussion of covariant probabilistic processors in Ref.~\cite{SBZ}. The earlier qubit analysis~\cite{QPL} considered representation constraints. Here the program may be any mixed state in a fixed space. The repeated comparison is related to the recycling argument of Ref.~\cite{YRC}. For an exact success branch, positivity bounds discarded Gram weight by the failure probability itself, even though a purification of that discarded branch has norm of order $\sqrt\eps$.

Randomized approximation of unitary channels can cancel first-order errors~\cite{AKT}. The trace-preserving interpolation of Ref.~\cite{HYM} gives the classical endpoint for compact smooth families without boundary. Its cancellation mechanism also enters Sec.~S3. The hybrid problem here allows a success flag and charges all classical labels, even when selection is randomized. Reference~\cite{TMP} derives quantum and classical memory bounds for retrieving measurements, with a different target set and success test. Reference~\cite{YMM} compares query rates for learning an unknown isometry. A program supplied from a known gate description need not be obtainable by any prescribed number of queries. None of these distinctions requires an assumption on the computability or continuity of the encoding.

\emph{Average performance.} Equation~\eqref{main} holds for Haar-average failure at most $\eps$ and mean unnormalized loss $\mathbb E[p_U-\bra U J_U\ket U]\le\delta$. Indeed, for a joint law of gates and programs, preserve the averages of the probe projector and these two losses in a finite convex combination over the compact space of gate--program pairs. Only the two absolute loss bounds in Eq.~\eqref{loss} are needed.

\emph{Resolving arbitrary gate lists.}---For an arbitrary family the Haar average need not be available. We construct a probe whose overlaps decay with pairwise distance. For $n\ge1$ let $\phi$ be maximally entangled between $\operatorname{Sym}^n(\C^d)$ and a copy. Its data state is invariant under collective unitaries, so each marginal is $I/d$. Set $\phi_U=(U^{\otimes n}\otimes I)\phi$. If $z_1,\ldots,z_d$ are the eigenvalues of $U^\dagger V$, the occupation basis gives
\begin{equation}
 \langle\phi_U,\phi_V\rangle=
 \frac{\sum_{k_1+\cdots+k_d=n}\prod_j z_j^{k_j}}
 {\binom{n+d-1}{d-1}},\qquad k_j\ge0 .
\end{equation}
Reorder so $|z_1-z_2|$ is maximal. It is at least $\dist(U,V)$ since $\sum_{a,b}|z_a-z_b|^2=2d^2\dist(U,V)^2$. Holding $k_3,\ldots,k_d$ fixed leaves a geometric sum of modulus at most $2/|z_1-z_2|$ for distinct gates. There are $\binom{n+d-2}{d-2}$ choices of the fixed occupations. Thus
\begin{equation}
 |\langle\phi_U,\phi_V\rangle|\le
 \min\left\{1,\frac{2(d-1)}{n\dist(U,V)}\right\}.
 \label{decay}
\end{equation}

Take $l=b+1$ independent copies of $\phi$, so $N=ln$. Choose a maximal $1/n$-separated list of $M$ gates with equal weights. For each gate, the shell
$2^j/n<\dist\le2^{j+1}/n$, $j\ge0$, contains at most $(1+2^{j+2})^b$ list entries. By Eq.~\eqref{decay} each corresponding overlap of the product probe is bounded by $[2(d-1)2^{-j}]^l$. Summing over shells bounds every absolute row sum of the unweighted Gram matrix by a constant $C_d$, since $l>b$. Before splitting labels this gives $\|\Omega\|_\infty\le C_d/M$.

For $0<\eta\le1/(4l)$ set $n=\lfloor1/(2l\eta)\rfloor$. Equation~\eqref{probe} yields
\begin{equation}
 D\ge M/(2C_d)\ge \cov(\F,1/n)/(2C_d).
\end{equation}
Since $1/n\asymp_d\eps+\sqrt\delta$, this proves Eq.~\eqref{quant}. For larger $\eta$ the covering count is bounded in terms of $d$ alone. At zero failure and zero error the no-programming theorem gives equality with the gate count~\cite{NC}. For mixed programs one may select a pure component per target by extremality of the unitary channel and certainty of success.

\hypertarget{proof2}{}\section*{S2. Exact label cost for an arbitrary family}
\emph{The quantum threshold.}---For a fixed label the success Choi operator depends completely positively on the program block: append $\proj\Phi$ and apply the hardware. For exact success each nonzero contribution to the rank-one Choi operator must be on the target ray. Some label and pure program component therefore succeed with probability at least $1-\eps$ on that ray. In a Stinespring representation the corresponding linear map takes that program vector to $\ket U\otimes a_U$, $a_U\ne0$. Independent target matrices give independent output vectors by applying dual functionals on the Choi factor. Thus the gates served by one label span at most $k$ complex dimensions.

A finite union of proper complex subspaces cannot cover all unitaries. A nonzero linear functional vanishing on an open patch of $\U(d)$ would vanish everywhere by real analyticity and connectedness, whereas unitaries span the matrix space. This proves Eq.~\eqref{threshold} with the local construction. More generally the minimum $k$ for exact success is the least dimension allowing a finite union of such subspaces to cover $\F$: cover each piece separately. We next quantify the number of labels.

Fix $1\le k\le d^2$ and $0<\eps<1$. Let $M_k(\F,r)$ be the minimum number of pieces covering $\F$ such that each piece spans at most $k$ complex matrix dimensions and lies in a radius-$r$ ball centered in that piece. Use $+\infty$ if no finite cover exists. Representatives are immaterial since multiplying a matrix by a phase leaves its complex span unchanged. Then
\begin{equation}
 L_k(\F,\eps,0)\asymp_d M_k(\F,\eps).
\end{equation}
Indeed, each piece can be covered by a bounded number of smaller pieces of radius $\eps/(4d)$ by the packing argument of Sec.~S1 applied inside the piece. Their spans cannot increase. The local row construction implements each with one label, padding the program by unused coordinates as needed. Conversely, assign each target to a label attaining at least $1-\eps$ success on a pure component as in the threshold proof. The assigned set has span at most $k$. For that set alone the chosen label is a processor of dimension $k$, so Eq.~\eqref{quant} covers it by at most $C_d k$ balls of radius $\eps$ centered in the set. Intersecting with the set preserves the span restriction. Since $k\le d^2$, the extra factor depends only on $d$.

In particular, for a connected real-analytic family parametrized by a connected real-analytic manifold, the least possible $k$ is its complex span dimension. Indeed, on the parameter manifold a finite union of closed inverse images of subspaces can cover the manifold only if one has interior. The squared norm of the projection of a normalized gate matrix onto the orthogonal complement of that subspace is phase invariant and real analytic. It therefore vanishes everywhere. For example the phase family $\operatorname{diag}(1,e^{iu})$ needs exactly two quantum dimensions, whereas a finite library needs only one.

\hypertarget{proof3}{}\section*{S3. Conditional errors and interpolation}
\emph{Classical programs.}---A $\sqrt\delta$-cover already gives a deterministic solution of Eq.~\eqref{crit} by applying the center. For diamond error, use barycentric interpolation~\cite{HYM} in the ambient group. In each radius-$h$ ball centered at $V$, write $U=V e^{iB}$ up to phase. For small $h$, the traceless Hermitian coordinates of $B$ lie in a cube of side $O_d(h)$ by the local expansion above. Mix its $2^m$ corner channels with product interpolation weights. The mean coordinate displacement from $B$ vanishes. Uniformly bounded second derivatives in diamond norm give error $O_d(h^2)$ by Taylor's theorem. The fixed hardware may implement corner gates outside $\F$. Taking the local mesh $h_{\rm loc}=c_d\sqrt\delta$ in place of $h$ with sufficiently small $c_d$ proves the upper bound in Eq.~\eqref{class}. For positive tolerances, choosing the better of this construction and the exact one proves the quantum upper bound since $\max(\eps,\sqrt\delta)\ge(\eps+\sqrt\delta)/2$.

For the reverse classical bound, simultaneously diagonalize the programs. Conditioned on success, the normalized Choi state is a mixture of at most $D$ fixed states $\sigma_j$, obtained by normalizing each nonzero basis-label output. At least one satisfies $\bra U\sigma_j\ket U\ge1-\delta$. All targets served by this label are within trace distance $\sqrt\delta$ of $\sigma_j$~\cite{FvdG}, hence within $2\sqrt\delta$ of any one of them. This proves Eq.~\eqref{class}, including the zero-error case. All converses for Eq.~\eqref{crit} apply to the diamond criterion by testing on $\ket\Phi$ and measuring $\proj U$.

For clarity, let $T(y)$ denote the unitary channel at a chart point $y$, with any noninterpolated coordinates held fixed. In a box of side $a$ in $l$ varying coordinates, the vertex weights $b_j$ from independent linear interpolation have $\sum_j b_j y_j=y$. With $H$ a bound on the norm of the second derivative as a bilinear map into channels' ambient linear space with diamond norm, Taylor's formula gives
\[
 \tfrac12\left\|\sum_j b_j T(y_j)-T(y)\right\|_\diamond
 \le \tfrac H4 \sum_j b_j\|y_j-y\|_2^2\le H l a^2/4 .
\]
The chart maps extend smoothly to a larger compact box. Thus one side-length constant works uniformly, also for vertices lying outside the chosen patch. For heralded implementations with success probabilities $s_j\ge1-\eps$, sampling $j$ with probability $(b_j/s_j)/\sum_i(b_i/s_i)$ yields the desired conditional channel and the harmonic mean success probability. Without this adjustment the first-order cancellation need not hold.

\hypertarget{proof4}{}\section*{S4. Sharpness and examples}
\emph{Sharpness of the comparison.}---Two equally likely labels suffice to test both coefficients in Eq.~\eqref{pair}. These tests concern the one-step inequality for finite lists, not the optimal asymptotic prefactor for universal hardware. Write $Z_0=\operatorname{diag}(1,-1)$ and $b_\pm=(\ket{01}\pm\ket{10})/\sqrt2$.

First choose $U_0=I$, $U_1=Z_0$, and $x_0=x_1=b_+$. Use the programs $\sqrt{1-\eps}\ket i+\sqrt{\eps}\ket f$ with $\ket0,\ket1,\ket f$ orthonormal. Measure this basis, announcing failure on $f$ and applying the indicated gate otherwise. Now $y_0=b_+$ and $y_1=-b_+$. The off-diagonal Gram entry changes from $\eps/2$ to $-\eps/2$, giving equality at $\delta=0$.

Next use the same one-dimensional program for both labels and always apply the identity. For targets $U_\pm=\exp(\pm i\theta Z_0)$ one has $\delta=\sin^2\theta$ and $\eps=0$. Choose $x_\pm=b_\pm$. The transformed vectors have overlap of magnitude $|\sin(4\theta)|$, so the left side of Eq.~\eqref{pair} is $|\sin(4\theta)|/2$. Dividing by $\sqrt\delta$ gives a limit of two as $\theta\downarrow0$.

\emph{Finite and irregular libraries.}---For $L$ equally spaced single-qubit phase gates, the metric between phases $u,v$ is $|\sin((u-v)/2)|$. Thus
\begin{equation}
 \dq\asymp\min\{L,(\eps+\sqrt\delta)^{-1}\},\qquad
 \dc\asymp\min\{L,\delta^{-1/2}\}.
\end{equation}
The constants hold uniformly in $L$. Within a sufficiently fine library the quantum advantage grows when $\sqrt\delta\ll\eps$. At fixed finite $L$ both costs saturate as the tolerances vanish. A parameter count alone misses this distinction.

For an infinite example, restrict the phase in radians to the middle-thirds Cantor set in $[0,1]$. At resolution $3^{-k}$ its $2^k$ level-$k$ intervals give an upper cover, while their left endpoints are separated by at least a constant times $3^{-k}$ in the gate metric. Hence $\cov(\F,r)\asymp r^{-\log 2/\log 3}$ for small $r$. This noninteger exponent also governs exact heralded memory as $\eps\downarrow0$.

For all qubit gates with $\delta=\eps^4$, quantum and classical dimensions scale as $\eps^{-3}$ and $\eps^{-6}$, respectively. In bits the leading costs differ by a factor of two. At $\delta=0$ for the full group the power of $1/\eps$ in Eq.~\eqref{sbz} is optimal, but whether $\eps^3\dq$ tends to $9/2$ for the full qubit group remains open.

\pdfbookmark[1]{II. Local geometry and Jordan structure}{part5}
\hypertarget{proof5}{}\section*{S5. From approximate matrix subspaces to physical processors}
Use $|A|^2=\Tr(A^\dagger A)/d$ and write $P$ for complex orthogonal projection onto the plane. A piece may have ball radius $Cr$ and residual $|(1-P)U|\le Ch$, for any fixed $C$. We prove that a bounded number of labels serves this entire piece, with constants depending only on $d,C$. This construction gives $L_k\lesssim_d M$. In the other direction, the argument following Eq.~\eqref{tube} extracts a bounded number of enlarged pieces per address. Refinement below converts these to standard pieces, giving $M\lesssim_d L_k$.

\emph{Refinement.} Split the ball into boundedly many subballs centered at members $V$ of the piece, with $|U-V|\le ar$ after phase choice, for any fixed small $a>0$. This follows by packing and $\min_\theta|e^{i\theta}U-V|\le\sqrt2\dist(U,V)$. Set $B_0=PV/|PV|$, complete it to an orthonormal basis $B_j$ of the plane and write $PU=\sum u_jB_j$. Then $|u_0|\ge1/2$ for small $r$, and $\sum_{j>0}|u_j|^2\le a^2r^2$. Put $z=(1-P)U/u_0$. Partition $|z|\le2Ch$ into boxes of diameter $bh$, for any fixed $b>0$. Replacing $B_0$ by $B_0+z_*$ at a box center gives a new plane with residual at most $bh$. Thus fixed changes of either radius affect $M$ by bounded factors. The same subdivision shows that the supremal Haar measure of a piece changes by bounded factors, by taking the largest subpiece.

\emph{Isotropic correction.} If $h\ge c\eps$ for a fixed small $c>0$, the classical construction of Sec.~S3 uses boundedly many labels per piece. Otherwise take $a$ small and use the original plane above. In the real orthonormal basis consisting of $\sqrt d E_{ij}$ and $i\sqrt d E_{ij}$, round each coordinate $z_l$ independently to a random $Z_l$ in $\{0,\pm 2\sigma\}$, where $\sigma=4Ch$ (initially take $C\ge1$). Prescribe mean $z_l$ and variance $\sigma^2$. The two nonzero probabilities are
\[
 (\sigma^2+z_l^2)/(8\sigma^2)\ \pm\ z_l/(4\sigma).
\]
They are nonnegative and sum to at most one since $|z_l|\le\sigma/2$. For each possible matrix $Z$, use a separate classical label with row
\[
 K_0=\sqrt{1-t}(B_0+Z),\qquad K_j=\sqrt{t/(2m)}B_j\quad(j>0),\qquad t=\eps/2 .
\]
Here $|B_0-V|=O_C(h)$ and $|Z|=O_{d,C}(h)$, and completing the basis gives $\sum_{j>0}B_jB_j^\dagger\le d^2 I-B_0B_0^\dagger\le(m+O_C(h))I$ (constants may depend on $d$). Thus the row times its adjoint is bounded by $[(1-t)(1+O_{d,C}(h))+t/2]I\le I$ for sufficiently small $c$. The program with components $u_0/\sqrt{1-t}$ and $u_j\sqrt{2m/t}$ has squared norm
\[
 W\le (1-t)^{-1}+2ma^2r^2/t\le(1-\eps)^{-1}
\]
for small $a$ and $c\le1$. This norm is common to all labels for the given target. After normalization the effective Kraus operator is $(U+u_0(Z-z))/\sqrt W$. Independence and the matrix-unit sum give the averaged success map
\[
 X\longmapsto W^{-1}[UXU^\dagger+\lambda\Tr(X)I/d],\qquad
 \lambda=2d^2|u_0|^2\sigma^2 .
\]
Its success $(1+\lambda)/W$ is independent of input and at least $1-\eps$. The row contraction ensures it is at most one. To make $\lambda\le h^2$, first refine the residual to $bh$ with sufficiently small $b$ and restart on that plane with $\sigma=4bh$, recentering at a member of the refined piece. In this last step use $|z_l|\le2bh$ and keep the earlier contraction estimates with the original larger constant $C$. In particular $\lambda\le32d^2 b^2h^2$ since $|u_0|\le1$. Subdivide the ball again if necessary. Neither $W$ nor the distribution of $Z$ is conditioned on the unknown data. The conditional half diamond error is at most $\lambda/(1+\lambda)$. This proves the upper bound without assuming that the projected matrices are unitaries. The argument also gives Eq.~\eqref{tube} for subsets, with ambient ball centers allowed.

\hypertarget{proof6}{}\section*{S6. Uniform local bounds and the Jordan criterion}
Put $n=d^2$, $m=n-1$ and let $V_k(r,h)$ be the supremal normalized Haar volume of a closed ball intersected with a closed tube at the admissible radii. A left translation moves its center to the identity. Lift to $\U(d)$ in coordinates $e^{iX}$ with $X$ Hermitian, $|X|\le C_dr$. This costs one phase direction of length comparable to $r$: each projective point of the ball admits an interval of representatives of that length inside the enlarged chart, by alignment with $I$. Haar density is smooth and bounded there. Thus an upper bound for Euclidean volume in this chart divided by $r$ gives a projective upper bound. The distance to a complex plane is phase invariant.

\emph{First derivatives.} Let $W$ be the complex normal space of dimension $q$. The residual coordinates are the real and imaginary parts of the inner products of an orthonormal frame of $W$ with $e^{iX}$. Their differential at zero has real rank at least $q$: the complex span of $i\operatorname{Herm}(d)$ is the whole matrix space. Equivalently the rank is the dimension of the real span of the Hermitian real and imaginary parts of the frame. Select $q$ independent scalar outputs $f$ and complement them by linear coordinates $y$ on the kernel of $Df(0)$. Uniform local inverse bounds follow by compactness of frames, using finitely many neighborhoods with fixed choices of minors. In detail, the map $X\mapsto(f(X)-f(0),y)$ has uniformly invertible derivative at zero on each smaller compact neighborhood. Its inverse and all fixed-order derivatives are bounded on a common ball by the inverse function theorem with parameters. Enlarging the coordinate box by a fixed factor is harmless for small $r$. Integrating over $|f|\lesssim h$ and $|y|\lesssim r$ yields
\begin{equation}
 V_k(r,h)\lesssim_d h^q r^{n-q-1}=B^{-1}.
 \label{basicvol}
\end{equation}
This includes the empty constraint list. Any cover costs at least $1/V_k$.

\emph{A cover valid at every dimension.} Cover the group by $O_d(r^{-m})$ balls using smooth charts. At each center translate to $I$ and choose $q$ orthonormal traceless Hermitians $A_j$. The ratios $\Tr(A_jU)/\Tr U$ have imaginary parts $O_d(r)$ and real parts $O_d(r^2)$ by Taylor expansion. Round them on a mesh of order $h$. For rounded values $z_j$ use the plane given by $\Tr[(A_j-z_j I)U]=0$. Its distance from the target is $O_d(h)$ since one can subtract the discrepancies along the $A_j$ directions, which do not affect the denominator. There are $O_d((r/h)^q F^q)$ choices per ball. Section S5 proves the upper bound in Eq.~\eqref{sandwich}.

\emph{When the tangent bound is sharp.} Let $J$ be a real $k$-dimensional space of Hermitians containing $I$ and closed under squares. Polarization gives closure under $(XY+YX)/2$, the Jordan product, and hence under powers of each individual element. Thus $e^{iX}\in J+iJ$ for $X\in J$. Near the identity the product
\[
 (Y,X)\mapsto [e^{iY}e^{iX}],\qquad Y\in J^\perp\subset\operatorname{Herm}(d),\quad X\in J\cap I^\perp
\]
is a chart by its derivative. Finitely many translates suffice. Grid $Y$ at scale $h$ and $X$ at scale $r$. For each rounded $Y_*$ the whole $X$ slice lies in $e^{iY_*}(J+iJ)$, giving $O_d(B)$ pieces. For example, all dimensions $1$ through $d$ occur by block-scalar diagonal spaces. Direct sums of real symmetric and complex Hermitian blocks give further examples. Existence at specified $(d,k)$ is decidable by imposing orthonormality, inclusion of $I$ and Jordan closure on a real basis, a finite polynomial system~\cite{Basu}.

Conversely suppose no such $J$ exists. Only limiting frames orthogonal to $I$ need be considered since a nonempty piece implies $|P_W I|=O_d(r)$. At a limiting frame with rank above $q$, one extra independent output reduces the volume in Eq.~\eqref{basicvol} by $O(h/r)$. At rank $q$, $W=A+iA$ for a real $q$-space $A$ of traceless Hermitians by the rank formula. Choose a Hermitian basis of $A$ as frame, using the same unitary frame change nearby. Take the imaginary outputs as $f$. The free space $J=A^\perp$ contains $I$. Some $H\in J$ and $D\in A$ have $\Tr(DH^2)\ne0$. On the slice with $f$ fixed, the real output against $D$ has nonzero second derivative in direction $H$ at zero. The inverse-coordinate acceleration contributes nothing because the real output has zero first derivative. This derivative stays bounded away from zero on a neighborhood in both frame and coordinates. On each line parallel to $H$ the sublevel length is $O(\sqrt h)$: split at derivative magnitude $\sqrt h$, using monotonicity of the derivative on the middle part and the mean value theorem on either side. Compactness supplies uniform constants for both rank cases. Thus
\[
 V_k\lesssim_d B^{-1}\min\{1,\sqrt h/r\}.
\]
In particular the two scaling classes are separated by a power whenever $h=r^a$ with fixed $a>2$.

\hypertarget{proof7}{}\section*{S7. Which quantum dimensions attain the tangent cost?}
Write $\mathcal J_d$ for the dimensions of real unital Jordan subalgebras of $\operatorname{Herm}(d)$. We give the dimension argument explicitly, since an abstract algebra and its realization on a specified number of levels are different data. For context on embedded Jordan systems see Ref.~\cite{BGW}. Define the series
\begin{equation}
 \mathcal P(x,y)=\prod_{b,l\ge1}
 \frac{1}{(1-x^{bl}y^{b(b+1)/2})(1-x^{bl}y^{b^2})(1-x^{2bl}y^{b(2b-1)})}.
 \label{poly}
\end{equation}
Then $k\in\mathcal J_d$ exactly when $[x^dy^k]\mathcal P>0$. Repetition of a generator is harmless since only positivity matters. The three factors correspond to real symmetric, complex Hermitian and quaternionic Hermitian blocks, respectively, repeated identically $l$ times. The quaternion representation uses the real span of $I,i\sigma_x,i\sigma_y,i\sigma_z$ in two complex dimensions, closed under multiplication and adjoint. A Hermitian array of $b$ such blocks has $b$ scalar diagonal entries and four parameters per off-diagonal pair. Taking direct sums proves sufficiency.

\emph{Necessity.} In a Jordan space split $I$ into mutually orthogonal projections that admit no further nontrivial splitting in the space. The diagonal and each unordered pair of off-diagonal blocks of every element belong separately to the space: take joint spectral projections of the commuting maps $X\mapsto(e_iX+Xe_i)/2$ for the chosen projections $e_i$. These projections are polynomials in the maps. Diagonal blocks are scalar, since spectral projection of a nonscalar block by powers within its corner would split it. Squaring a nonzero off-diagonal block shows that $MM^\dagger$ and $M^\dagger M$ are scalar on their respective corners. Thus connected corners have equal size, and each such $M$ is a scaled unitary. Jordan products along two adjacent edges realize matrix multiplication up to a factor of two, so connected components are complete graphs.

In a component with $b\ge2$ corners of size $l$, choose bases via edges at the first corner so each such edge contains $I_l$. Products then put $I_l$ on all edges. With $b\ge3$, multiplication by these identities transports an entry to any ordered edge, including its reversal via a third corner. Thus all oriented edge spaces equal one real space closed under multiplication and adjoint. Polarization against $I_l$ shows that each element is scalar plus a skew-Hermitian element. Orthonormal skew generators in normalized real trace inner product square to $-I_l$ and anticommute. Two force their product as a third, and no fourth exists since it would commute and anticommute with that product. Hence the edge dimension is $1,2$ or $4$. In the last case $l$ is even, since a second skew generator interchanges the two eigenspaces of the first. Counting the diagonal and edge dimensions gives precisely the three types in Eq.~\eqref{poly}. A single corner is the scalar type.

With $b=2$ an edge can contain $I_l$ and $u$ orthogonal skew generators without multiplicative closure. Its component has dimension $3+u$ and size $2l$. The commuting involutions $iA_{2j-1}A_{2j}$ of paired generators have all joint sign spaces of equal size, since $A_{2j-1}$ flips just the $j$th sign. Thus $2^{\lfloor u/2\rfloor}$ divides $l$. For $u\ge4$, $3+u\le2l$, so that dimension is realized by a partition into scalar blocks. The cases $u=0,1$ give the first two types. For $u=2,3$ the scalar partition works if $l\ge4$. At $l=2$ the required dimensions five and six are realized on four levels by a complex two-level block plus a scalar block, and two real symmetric two-level blocks, respectively. This suffices for the dimension spectrum without identifying inequivalent embeddings.

\emph{Four-level example.} At $d=4$ the support in $y$ of $[x^4]\mathcal P$ is $\{1,\ldots,8,10,16\}$. Indeed a single four-level block contributes one of $1,3,4,6,10,16$, while partitions into smaller blocks contribute $2$ through $8$, or $10$ from a complex three-level block and a scalar. Thus at $h=r^3$ and $k=8,9,10,11$, Eq.~\eqref{nearest} adds $0,1,0,1$ to the tangent exponents $47-2k$. The resulting exponents $31,30,27,26$ give the three successive savings in Fig.~\ref{fig:exchange}.

\emph{Counting exceptions.} Let $G(d)=d^2-|\mathcal J_d|$. Then, as $d\to\infty$,
\begin{equation}
 G(d)=\tfrac{4\sqrt2}{3}d^{3/2}+O(d^{5/4}),\qquad
 \min\{k\ge1:k\notin\mathcal J_d\}=d^2-2\sqrt2\,d^{3/2}+O(d^{5/4}).
 \label{count}
\end{equation}
To see the lower-dimensional coverage, realize dimension $k>1$ by a full complex block of size $b=\lfloor\sqrt{k-1}\rfloor$ and recurse on $j=k-b^2\in[1,2b+1]$. A terminal scalar block absorbs any unused levels. The total size $C(k)=b+C(j)$ with $C(1)=1$ is $O(\sqrt k)$ by induction since $\sqrt j=O(k^{1/4})$. Expanding twice gives $C(k)\le\sqrt k+\sqrt2 k^{1/4}+O(k^{1/8})$. Thus all $k\le(d-\sqrt{2d}-A d^{1/4})^2$ occur for a sufficiently large absolute $A$.

For the remaining high dimensions, any realization must have a full complex block of size $u>d/2$. Otherwise if all blocks have size at most $d/2$, their squared sizes sum to at most $d^2/2$. A larger block of any other type contributes at most $u(u+1)/2$ by Eq.~\eqref{poly}, and the remaining dimensions contribute at most $(d-u)^2$, together at most $d^2/2+O(d)$. Here a repeated full block with multiplicity greater than one counts as a single block of the other type for this bound. Now group dimensions by $b=d-s=\lfloor\sqrt{k-1}\rfloor$. For $k<d^2$ the full block must have $u\le b$ as the remaining levels require at least one dimension. Monotonicity of $u^2+(d-u)^2$ above $d/2$ forces $j\le s^2$. Conversely all $j\le s^2-O(s^{3/2})$ are realizable by the preceding construction on $s$ levels, with an absolute choice of the constant. Therefore the number missing in a row is $(2d-s^2)_++O(1+s^{3/2})$. Only $s\le\sqrt{2d}+O(d^{1/4})$ contribute. Summing and comparing the leading sum with its integral gives Eq.~\eqref{count}. The first omission estimate follows from the coverage bound and taking $s=\lfloor\sqrt{2d}\rfloor-2$, $j=s^2+1$ for large $d$. These are counts of fixed-dimension scaling laws. No uniformity in $d$ of the processor constants is implied.

\hypertarget{proof8}{}\section*{S8. The first curvature cost outside the Jordan dimensions}

With the notation of Sec.~S6, we prove $L_k\gtrsim_d BF$ for every non-Jordan dimension. Consequently if $k$ is not a Jordan dimension but $k-1$ is one, then $L_k\asymp_d BF$ by the construction in Sec.~S9. A single extra quantum level beyond such a Jordan space thus saves exactly a factor of order $1/r$ in classical labels when $h<r^2$.

We work in the real space of Hermitian matrices with normalized trace inner product, writing $X\circ Y=(XY+YX)/2$. Call $k$ feasible if some unital Jordan subspace has dimension $k$. We use the following algebraic observation.

\textbf{Lemma 1 (small defect support).} Let $J$ be a real $k$-plane containing $I$, with defect
\[
 C(X,Y)=P_{J^\perp}(X\circ Y),\qquad
 K=\{a\in J:C(a,J)=0\}.
\]
If $\dim J-\dim K\le2$, then $k$ is feasible.

All complements below are real trace-orthogonal complements in the indicated spaces. In particular $K$ is the intersection of the radicals of the scalar components of $C$, not a priori a subalgebra. We must construct a space of the prescribed dimension on the \emph{same} Hilbert space. The construction need not contain the original generators.

\emph{Enlargement by one dimension.} If a unital Jordan space $A$ admits a commuting Hermitian matrix outside $A$, then $\dim A+1$ is feasible. Indeed, some spectral projection $P$ of that matrix lies outside $A$. The elements of $A$ supported on $P$ and $I-P$ form orthogonal ideals $A_1,A_2$. Their joint orthogonal complement $A_3$ in $A$ is also an ideal by trace associativity. The three components of $I$ are their respective identities $e_i$, which are pairwise orthogonal projections. This follows since products between distinct ideals are zero and $e_i\circ a=a$ forces $a=e_i a e_i$ in that ideal. Since $P$ commutes with $A$, the map $a\mapsto Pa$ preserves the Jordan product and has kernel $A_2$ on $A$. Its restriction to $A_3$ is injective, as is the restriction to the other block. Moreover $A_3\ne0$ since otherwise $P=e_1$. Thus $Pe_3$ and $(I-P)e_3$ are both nonzero and, together with $e_1,e_2$, sum to $I$. Keep $A_1,A_2$, take the restriction of $A_3$ to $Pe_3$, and use independent scalars on $(I-P)e_3$. Their direct sum has the claimed dimension.

\emph{Proof of Lemma 1. Codimension at most one.} If $K=J$ there is nothing to show. In the other cases $I\in K$. For $a\in K$, $a^2,a^3\in J$ and
\[
 C(a^2,a^2)=0
\]
since $a^4=a\circ a^3\in J$. In codimension one the defect descends to a nonzero symmetric bilinear map on the line $J/K$. Its diagonal vanishes only at zero. Hence $a^2\in K$, so $K$ is Jordan. For a unit $X$ spanning $J\ominus K$, trace associativity gives $a\circ X=\lambda(a)X$. The equation $aX+Xa=2\lambda(a)X$ implies $aX^2=X^2a$ by multiplying on opposite sides by $X$ and subtracting. Hence $X^2$ commutes with $K$, and $X^2\notin J$ by nonzero defect. Apply the enlargement fact.

\emph{Codimension two with $K$ Jordan.} Suppose $\dim K=k-2$ and first assume $K$ is Jordan. Its orthogonal complement $V$ in $J$ is invariant under multiplication by $K$ in the Jordan product. As in Sec.~S7, decompose $I$ in $K$ into mutually orthogonal nonzero projections $e_i$ admitting no further splitting in $K$. The operators $e_i\circ(\cdot)$ are commuting self-adjoint operators preserving $K,V$, so both spaces split into diagonal blocks $ii$ and Hermitian pairs of off-diagonal blocks $ij$. In $K$ each diagonal block consists of scalars by spectral calculus and maximality of the splitting. Consequently every nonzero element of $K_{ij}$ has off-diagonal entry a scaled isomorphism of equal-size blocks, by taking its square.

The two-dimensional space $V$ occupies at most two block types, counting $ij$ and $ji$ only once. Let $S$ be the set of indices they touch. No nonzero $K$ block can link $S$ to its complement, since multiplying it by an incident $V$ block produces a nonzero component of a new type. We retain the complement and realize $\dim K_S+2$ on the $N$ coordinates of $S$. Here $K_S$ denotes the summand of $K$ supported on $S$, and $N=\sum_{i\in S}\operatorname{rank}e_i$. To check the block argument, let $M$ denote a nonzero $ij$ link in $K$. Acting on a block $B$ at $ii$ produces the $ij$ entry $BM/2$, and acting on a $j\ell$ link $T$ for distinct indices produces the $i\ell$ entry $MT/2$. Both maps are injective in the indicated argument since $M$ is invertible. A diagonal $V$ block is traceless, so its corner has size at least two.

For use in the count, every dimension from $1$ through $N+2$ is feasible on $N\ge2$ coordinates by block scalars, then a real symmetric or complex Hermitian two-by-two block with scalar singletons. Dimension six on three coordinates is also feasible by real symmetric matrices.
\begin{itemize}
\item[$\bullet$] If a single type $ii$ occurs twice, the desired dimension is three on $N\ge2$. For a single $ij$ occurring twice, $K_{ij}\circ V_{ij}=0$ because these products are diagonal and lie in $V$. Choose a vector $v$ in block $j$ where the two independent off-diagonal entries in $V_{ij}$ have real-linearly independent images. Such a vector exists since a nonzero complex-linear map has real rank at least two, and a second map pointwise real-collinear with it is a constant real multiple, by testing sums of vectors with independent images. More explicitly, if the maps are $R,S$ and $Sv\in\mathbb R Rv$ whenever $Rv\ne0$, comparing $v,w,v+w$ with independent $Rv,Rw$ equates their multipliers. A third image independent of either collinear image gives the same conclusion in the collinear case. On $\ker R$, subtract the identities at $w+v$ and $w$ with $Rw\ne0$. Evaluation at $v$ is injective on $K_{ij}$ by the isomorphism property, and its image is real-orthogonal to both images from $V_{ij}$ by the vanishing Jordan product. Thus $\dim K_{ij}\le N-2$ if nonzero, giving the required dimension $\le N+2$.
\item[$\bullet$] For two disjoint types there are no linking $K$ blocks by the same new-type argument. Add one dimension separately on each support. A single $ii$ requires dimension two on at least two coordinates. A single $ij$ needs $3+\dim K_{ij}$, at most its support size plus two by the preceding evaluation argument with one image.
\item[$\bullet$] For $ii,ij$ the space $K_{ij}$ must vanish, since twice multiplying a nonzero $V_{ii}$ element by the same nonzero $K_{ij}$ element would produce the nonzero $jj$ component $M^\dagger B M/2$. The desired dimension is four. For $ij,ik$ the product of a nonzero $K_{ij}$ link with $V_{ik}$ would give a forbidden $jk$ link, and likewise with $j,k$ exchanged. Thus only $K_{jk}$ can be nonzero off the diagonal, and it has dimension at most one by injectivity of multiplication by a fixed nonzero $V_{ij}$ element into the one-dimensional $V_{ik}$. The desired dimension is at most six on $N\ge3$.
\end{itemize}

\emph{When the radical is not a Jordan space.} Finally suppose $K$ is not closed under squares. The vectors $a^2$ modulo $K$ lie on a common line in $J/K$. Indeed a nonzero scalar component of the defect gives a nonzero binary quadratic form vanishing on all these vectors. Its real zero set is contained in the union of at most two lines, and a polynomial map into that union has image in one of them by the absence of zero divisors in the polynomial ring. Choose orthonormal $X,Y$ in $J\ominus K$ with $Y$ along this line. Then $C(Y,Y)=0$ and $C(X,Y)\ne0$ by the definition of $K$. Write $a^2=b+cY$ with $b\in K$. Compare terms linear in $t$ in the matrix identity
\[
 ((a+tY)^2)^2=(a+tY)\circ((a+tY)^2\circ(a+tY)).
\]
After projection onto $J^\perp$ the left side gives $4c\langle X,a\circ Y\rangle C(Y,X)$ and the right gives $c\langle X,a\circ Y\rangle C(Y,X)$, since $a^2\circ Y\in J$. Hence $a\circ Y\in A:=K+\mathbb RY$ for all $a\in K$, by density of $c\ne0$. More explicitly, the differentiated right side has terms $Y\circ a^3$ and $a\circ[2(a\circ Y)\circ a+a^2\circ Y]$. The second is in $J$ by the definition of $K$, while the $X$ component of $a^3=a\circ(b+cY)$ is $c\langle X,a\circ Y\rangle$ since $K\circ K\subset A$ by polarization. At this point $A$ need not yet be closed under squares. What we know is $K\circ A\subset A$. For $a\in K$, the self-adjoint multiplication $L_a:Z\mapsto a\circ Z$ preserves both $A$ and $J$, hence the line $J\ominus A=\mathbb RX$. Write $L_aX=\lambda(a)X$. Then
\[
 \langle X,a^4\rangle=\langle L_a^4X,I\rangle=\lambda(a)^4\langle X,I\rangle=0 .
\] Squaring $cY=a^2-b$ for one such $a$ shows $\langle X,Y^2\rangle=0$, since $a^2\circ b,b^2\in A$. Thus $A$ is Jordan. Also $X^2$ commutes with $K$ and hence with $Y$. If $X^2\notin A$ the enlargement fact applies.

\emph{Reduction to the support of $X$.} It remains to treat $X^2\in A$. Let $S$ be the support of $X^2$. By polynomial spectral calculus $S\in A$, and $S$ commutes with $A$. Thus $A=SA\oplus(I-S)A$ with both summands in $A$ because $Sa=S\circ a$ for $a\in A$. The complementary ideal lies in $K$: each of its elements $b+cY$ with $b\in K$ annihilates $X$, so $0=C(X,b+cY)=cC(X,Y)$ forces $c=0$. Its unit and therefore the support projection lie in $K$. Multiplication by the complementary projection maps $K$ into that ideal. Consequently $K$ splits over these two supports and the failure of square closure persists on the support of $X$. Write $A_c=(I-S)A$. On the remaining support we have $K'=SK$, $A'=SA$, $\dim A'=\dim K'+1$ and $X=SX$ invertible there. The unit is $S$, and $\lambda(S)=1$. It suffices to construct dimension $\dim A'+1$ on this support, since restoring $A_c$ gives $k$. 

Drop the primes and write $I$ for the reduced unit. Write $K=\mathbb RI\oplus V_0$ where $V_0=\ker\lambda$ anticommutes with $X$. The space $H$ of elements of $A$ commuting with $X$ is Jordan of dimension two. Indeed it meets $K$ in the scalars by invertibility, and some square from $V_0$ lies outside $K$ since $K$ is not Jordan. Therefore $H$ is spanned by two complementary projections $P,Q$. Dimension and the trivial intersection give $A=H\oplus V_0$. In particular the elements of $A$ anticommuting with $X$ are exactly $V_0$: a commuting part that also anticommutes vanishes by invertibility. Products of two anticommuting elements commute with $X$, and Jordan multiplication by a commuting element preserves anticommutation. Thus $V_0\circ V_0\subset H$ and $H\circ V_0\subset V_0$. In particular $V_0$ splits into its diagonal and off-diagonal types for $P,Q$. Any nonzero off-diagonal element would be a scaled isomorphism since its square is in $H$, and would exclude any nonzero single diagonal type since their product would be nonzero off-diagonal. In that case each $v\in V_0$ would have only a link $M$, with $MM^\dagger$ and $M^\dagger M$ scalar on the two corners. Their nonzero spectra agree, so $v^2$ would be scalar, contradicting $V_0^2\not\subset K$ (here $V_0^2$ denotes the set of squares). Thus $V_0$ is block diagonal. At least one of $PX,QX$ lies outside $A$ because their sum is $X\perp A$. Adjoin it to $A$. For instance $(PX)^2=PX^2\in H$ since $X^2\in H$ and $P$ commutes with $X$. Also $(PX)\circ v=P(X\circ v)=0$ for block-diagonal $v\in V_0$, and multiplication by $H$ preserves the line of $PX$. The same reasoning applies to $QX$. This completes the proof.

\textbf{Lemma 2 (a uniform two-dimensional pencil).} Let $\mathcal H$ be a real linear space of symmetric operators, each of rank at most two. If the sum of their ranges has dimension at least three, there are $Q,R\in\mathcal H$ and $c>0$ such that
\[
 s_2(\alpha Q+\beta R)\ge c\qquad(\alpha^2+\beta^2=1),
\]
where $s_2$ is the second singular value.

\emph{Proof.} Two rank-one symmetric matrices with different ranges have a rank-two sum. Thus we can take $Q$ of rank two. Write $E=\operatorname{ran}Q$ and choose $R$ whose range is not contained in $E$. In the splitting $E\oplus E^\perp$ the top block $Q_E+tR_{11}$ is invertible for small $t$. The Schur complement must vanish because the full rank is at most two. Hence
\[
 tR_{22}=t^2R_{21}(Q_E+tR_{11})^{-1}R_{12}.
\]
Dividing by $t$ and passing to zero gives $R_{22}=0$, so $R_{12}\ne0$. For unit $v\in E$ and $w\in E^\perp$ with $\langle v,Rw\rangle\ne0$, the compression of $\alpha Q+\beta R$ to their span has determinant $-\beta^2\langle v,Rw\rangle^2$. This handles $\beta\ne0$. The two remaining points give $\pm Q$. Continuity on the unit circle proves the claim.

\emph{Application to local volumes.} For infeasible $k$, consider a limiting frame of minimum differential rank as in Sec.~S6. On $J$ the stationary slice Hessians are the scalar components of $-C$. The orthogonal complement of the sum of their ranges is their common kernel $K$. Lemma 1 therefore gives joint support of dimension at least three. Write $\tau=h/r^2<1$. If a single Hessian has rank at least three, the scalar Fourier estimate of Sec.~S9 gives relative volume $O_d(\tau)$. Otherwise retain the two outputs of Lemma 2. The positive minimum there persists, with half the constant, for nearby frames and small offsets by continuity uniformly on the coefficient circle. Section S9 with two outputs and $p=2$ gives $O_d(\tau)$ without a logarithm. For higher differential rank the extra factor $h/r\le\tau$ follows from Sec.~S6. A finite cover of the limiting frames now gives the claimed uniform loss.

\pdfbookmark[1]{III. Sharp costs and exchange bounds}{part9}
\hypertarget{proof9}{}\section*{S9. Curvature bounds at small codimension}
For $d\ge3$ and $0\le q=d^2-k\le d-1$, the estimates of this section and Sec.~S10 give
\begin{equation}
 L_k\asymp_d BF^{\gamma_q},\qquad
 \gamma_q=\min\{q,d-2\},\qquad E_k(a)=k-1+aq+\gamma_q(a-2)_+ .
 \label{curved}
\end{equation}
The case $q=0$ follows from Eq.~\eqref{sandwich}. For $1\le q\le d-2$ we need a lower bound when $h<r^2$. Work in the lifted chart of Sec.~S6, retaining the phase direction. Use $q$ selected outputs $f$ as coordinates, and call the remaining $q$ outputs $g$. On each fixed $f$ slice, integrate in $y$ with a smooth nonnegative cutoff equal to one on the needed box and supported on a larger box of size $O_d(r)$. We claim the volume fraction with $|g|\lesssim h$ is bounded by
\begin{equation}
 C_d (h/r^2)^q
 \begin{cases}1+\log(r^2/h),&(d,q)=(4,2),\\1,&\text{otherwise}.\end{cases}
 \label{frac}
\end{equation}

\emph{Hessian rank.} For a unit real vector $\omega\in\mathbb R^q$ consider $\phi=\omega\cdot g$ in the slice coordinates. At the chart origin either its $y$ gradient is nonzero, or subtracting a real linear combination of $f$ makes the full differential zero. The adjusted scalar is $\operatorname{Re}\Tr(D^\dagger e^{iX})/d$ with $D$ a nonzero matrix, since the $2q$ real linear functionals on the ambient matrix space are independent. Vanishing differential on $i\operatorname{Herm}(d)$ makes $D$ Hermitian. For limiting frames it is traceless. Its slice Hessian is the restriction of $-\Tr(DX^2)/d$ as a quadratic form to $\ker Df(0)$, since the adjusted scalar is stationary and the subtracted functions are constant on the slice.

If $D$ has $s\ge2$ nonzero eigenvalues, diagonalization shows the full real Hessian rank is at least
\[
 d^2-(d-s)^2-2\lfloor s^2/4\rfloor
 \ \ge\ R_d:=\min\{4d-6,\lceil d^2/2\rceil\}.
\]
Indeed zero eigenvalues remove the zero block, and only opposite nonzero eigenvalue pairs can remove further off-diagonal entries, two real coordinates per pair. The bound follows by concavity of $2ds-3s^2/2$ on $[2,d]$ and integrality. Restricting to codimension $q$ loses at most $2q$ in rank by deleting rows and columns. Thus $p=R_d-2q>2q$ for $1\le q\le d-2$, except at $(4,2)$ where $p=2q$. By compactness of the limiting frames and frequencies, finitely many choices suffice: either a first derivative stays bounded away from zero or the Hessian in a fixed $p$-plane stays uniformly close to an invertible matrix throughout a small chart. These alternatives apply also to all nearby frames and small slice offsets, with no lower bound needed on nonzero singular values of the entire first derivative.

\emph{Sublevel estimate.} Rescale $y=rz$ and let $G(z)=g(f,rz)/r^2$, writing $g$ in inverse coordinates. With a fixed smooth compact cutoff $\chi$ as above in scaled variables,
\[
 \left|\int \chi(z)e^{i\lambda\omega\cdot G(z)}dz\right|
 \lesssim_d(1+|\lambda|)^{-p/2}.
\]
All derivatives of order at least two of the phase function $\omega\cdot G$ are uniformly bounded at each fixed order. In the first-derivative case integrate by parts repeatedly in that direction, whose derivative has magnitude at least $c/r$. Otherwise freeze all but the selected $p$ variables. For completeness, square the absolute value of the integral in those variables and set the difference of the two arguments to $u$. The gradient of the phase difference has magnitude at least $c|u|$ by integrating the Hessian along the segment in a convex box where it stays close to the same invertible matrix. All positive-order derivatives of the difference are $O_d(|u|)$ at each fixed order. For $u\ne0$ integrate by parts using the gradient divided by its squared norm, obtaining $O_{d,N}((1+|\lambda||u|)^{-N})$ for the inner integral. Integration in $u$ with $N>p$ and a square root give the estimate, uniformly in the frozen variables.

Set $\tau=h/r^2$. Majorize the indicator by a smooth compactly supported function of $G/\tau$ equal to one on the required ball. Fourier inversion bounds the integral by a constant times
\[
 \tau^q\int_{\mathbb R^q}(1+\tau|\xi|)^{-2q-2}(1+|\xi|)^{-p/2}\,d\xi .
\]
Polar integration proves Eq.~\eqref{frac}. Multiplying by the free volume $r^{n-q}$, the selected output volume $O_d(h^q)$ and the phase factor $1/r$ gives the claimed converse. Section S10 removes the borderline logarithm.

\emph{Partial curvature costs.} The same Fourier integral with $0<p<2q$ is $O_d(\tau^{p/2})$, by splitting the radial integral at $1/\tau$. Consequently if $0<R_d-2q<2q$ then $L_k\gtrsim_d BF^{(R_d-2q)/2}$. One may improve $R_3$ to six: a traceless Hermitian with three nonzero eigenvalues cannot have an opposite pair, while two nonzero eigenvalues give rank six. For $d=3,q=2$ this yields $p=2$ and a lower bound $BF$. Both output coordinates are used in Fourier inversion, so there is no borderline logarithm here.

There is a complementary construction. If a unital Jordan space $J$ of dimension $j\le k$ exists, then
\[
 L_k\lesssim_d B F^{\min(q,k-j)}.
\]
It suffices to treat $h<r^2$. Work in each of $O_d(r^{-m})$ translated balls. Split the traceless Hermitians orthogonally into $J\cap I^\perp$, a space $Z_0$ of dimension $k-j$ and a space $Y_0$ of dimension $q$. Use the local product chart $[e^{iY}e^{iZ}e^{iX}]$ in the corresponding reverse order. All coordinates have size $O_d(r)$. Round $Y$ to mesh $h$ and $Z$ to mesh $h/r$, writing the rounded values $Y_*,Z_*$. After removing $e^{iY_*}e^{iZ_*}$ on the left the result is
\[
 e^{iX}+i(Z-Z_*)+O_d(h)
\]
in matrix norm. Indeed the error of the linear increment of the exponential is $O_d(r|Z-Z_*|)$ by bounded second derivatives and the two rounded factors are unitary. The displayed leading terms lie in the complexification of $J\oplus Z_0$. Counting the $O_d((r/h)^q F^{k-j})$ choices per ball and using the earlier upper bound proves the assertion.

\emph{All qutrit dimensions.} For $d=3$ the resulting constant-factor classification is
\[
 \begin{array}{c|ccc}
 k & 1,2,3,4,5,6,9 &7&8\\ \hline
 L_k/B &\asymp 1 &\asymp F &\asymp F
 \end{array}
\]
The first three dimensions use diagonal spaces. Dimensions four and five use a real symmetric or complex Hermitian two-by-two block plus one scalar. Dimension six uses real symmetric three-by-three matrices. For seven take $j=6$ in the construction and apply the improved Hessian bound above. For eight, $q=1$ and $p=R_3-2>2$ give the lower bound $BF$ by the noncritical integral above and the upper bound by Eq.~\eqref{sandwich}, and nine is the full space. In particular dimension seven realizes a strictly intermediate curvature exponent between zero and $q=2$ for $F\to\infty$.
\section*{S10. One redundant constraint at codimension \texorpdfstring{$d-1$}{d-1}}\hypertarget{proof10}{}
Here $d\ge3$, $q=d-1$ and $h<r^2$. For $d=2$ the three-dimensional real symmetric space gives the claim directly by Sec.~S6. We show that the factor beyond $B$ is exactly $F^{q-1}$. In particular the number of quadratic constraints that cost memory stops increasing at this step.

\emph{A cover exploiting unitarity.} Use the complex plane on which the first row equals the transpose of the first column. There are $q$ independent complex equations. Write the off-diagonal first column and transposed first row of a unitary as $a+b$ and $a-b$, with $a,b\in\C^q$. Their equal norms imply
\begin{equation}
 \operatorname{Re}(a^\dagger b)=0 .
 \label{redundant}
\end{equation}
Near $I$ at scale $r$, $\operatorname{Re}a$ and $\operatorname{Im}b$ are $O_d(r^2)$ because the linear displacement is anti-Hermitian. We arrange $|\operatorname{Im}a_1|\gtrsim r$ throughout each patch.

Indeed cover the group by $O_d(r^{-m})$ translates of a radius-$cr$ ball at $I$ for small fixed $c$. In local phase representatives write the translated gates as $e^{irH}$ with $|H|\le C_dc$. First move the center by setting $V=\exp[ir(E_{12}+E_{21})]e^{irH}$. Use two adjustable left multipliers
\[
 U'=\operatorname{diag}(1,e^{2rR(y)})e^{rT(x)} V,\qquad
 T(x)=\begin{pmatrix}0&-x^t\\x&0\end{pmatrix},\qquad
 R(y)=ye_1^t-e_1y^t ,
\]
where $x,y\in\mathbb R^q$, $y_1=0$ and $e_1\in\mathbb R^q$. Both generators are real skew-symmetric. Evaluate $a,b$ at $U'$ and solve
\[
 \operatorname{Re}b/r=0,\qquad (\operatorname{Im}b)_{2:q}/r^2=0 .
\]
These outputs extend analytically to $r=0$ by the first-order anti-Hermitian expansion. At $H=x=y=0$ they vanish for every $r$. The limiting Jacobian in $(x,y_{2:q})$ is block triangular with identity diagonal blocks. Indeed $T$ changes $\operatorname{Re}b$ by $rx$ at first order, while the lower rotation leaves the first row unchanged and rotates the off-diagonal column $i\sin(r)e_1$ at the base point. Its differential contributes $ir\sin(r)y$ to $b$. Hence the implicit function theorem gives uniformly bounded small solutions for all small $H,r$. Since $\operatorname{Im}a_1/r$ extends continuously with value one at the origin, Eq.~\eqref{redundant} forces $\operatorname{Im}b_1=0$ there as well.

Round $x$ at mesh $h/r$ and $y$ at mesh $h/r^2$. The derivative of $b$ in $x$ is $O_d(r)$ and in $y$ is $O_d(r^2)$ because the latter rotation acts only on a column tail of length $O_d(r)$ and does not change the first row. Thus the residual is $O_d(h)$ and the corrected unitary stays within $O_d(r)$ of $I$. Pulling the plane back by each fixed left multiplication preserves its complex dimension and the metric. Section S5 now gives
\[
 L_k\lesssim_d r^{-m}(r/h)^q(r^2/h)^{q-1}=BF^{q-1}.
\]
The construction uses the equality of row and column norms only after the other equations are solved. Rounding a generic complex displacement before imposing that equality would lose the saving.

\emph{Converse outside four dimensions.} In Sec.~S9 one can take $R_d=4d-6$ for $d\ne4$, $d\ge3$. For $d=3$ see the argument there. For $d\ge6$ the stated minimum already gives this value. For $d=5$ the bound for $s=2,3,4$ is at least fourteen. At $s=5$ six opposite pairs would require two equal eigenvalues opposite to the remaining three equal ones, violating zero trace. Hence at most five such pairs occur. Thus $p=2q-2$ and the Fourier integral of Sec.~S9 gives $O_d(\tau^{q-1})$ without a logarithm.

\emph{The four-dimensional converse.} Here $q=3$. Work at a limiting normal space $W$ as in Sec.~S6 and set $A=W\cap\operatorname{Herm}(4)$, $t=\dim_{\mathbb R}A$. Choose the three primary real outputs $f$ with independent differentials to include the imaginary outputs against a basis of $A$. This is possible by extending the independent differentials. Complete to six real outputs using three $g$ coordinates. On the slice, the stationary linear combinations of $g$ correspond bijectively to $A$: subtract the unique primary combination canceling the full derivative, as in Sec.~S9. In fact the ambient real scalar functionals are precisely $\operatorname{Re}\Tr(D^\dagger U)/4$ for $D\in W$, and stationarity is exactly Hermiticity of $D$. Write $T_0=\ker Df(0)$ in the Hermitian chart. For $t\le1$ two further independent derivatives suffice, giving a factor $O((h/r)^2)$. If every stationary unit direction has restricted Hessian rank at least four, Sec.~S9 with three outputs and $p=4$ gives $O(\tau^2)$.

Otherwise some $D\in A$ has rank below four for the restricted quadratic form. Its full Hessian rank must be below ten. Counting opposite pairs as in Sec.~S9 shows that only a nonzero multiple of $\operatorname{diag}(I_2,-I_2)$ up to conjugation is possible. Normalize to this diagonal matrix. Its Hessian has rank eight and kernel $K$ consisting of Hermitian off-diagonal block matrices. Necessarily $K\subset T_0$, since otherwise the image of $T_0$ modulo $K$ has codimension at most two and the restricted rank is at least four. Thus $A\subset T_0^\perp$ consists of block diagonal matrices. Elements of $A$ orthogonal to $D$ are traceless on each block separately.

If $t=2$, choose such a nonzero element $P$. The eigenvalues of $D+uP$ are $1\pm u b,-1\pm u c$ for block eigenvalue magnitudes $b,c$ not both zero. For small nonzero $u$ there are at most two opposite pairs, hence full rank at least twelve and restricted rank at least six. Retain this stationary combination of $g$ and one nonstationary combination. In their two-dimensional span the only stationary line has rank at least six. Section S9 with two outputs and $p=6$ gives $O(\tau^2)$.

If $t=3$, complete $D$ by $P,Q$ orthogonal to $D$ in $A$. Use the two real outputs against $P$ and $D+Q$. On $T_0=K\oplus (T_0\cap K^\perp)$ their Hessians have no cross terms between these summands. On the second summand the forms against $P,Q$ vanish: the blocks of $X$ have the same scalar part and the square of a traceless Hermitian two-by-two matrix is scalar, so the only remaining pairing is proportional to $\Tr(PX)$ or $\Tr(QX)$. The form against $D$ has rank at least two there. On $K$ it vanishes, whereas every nonzero combination of $P,Q$ has rank at least four there. Indeed after separate block diagonalizations the four complex entries have weights $\pm b\pm c$, at least two nonzero. Hence every direction of the retained pencil has rank at least six except possibly the $P$ line. If its rank is four, the following argument removes the borderline logarithm.

\emph{Averaging near the exceptional line.} Let $\phi_u$ be the unscaled slice output for $P+u(D+Q)$ in free coordinates $y$, $|u|$ small. Constants below are uniform for nearby frames, small slice offsets and small $r$. At the limiting origin choose four coordinates $v$ in $K$ with invertible $P$ Hessian, and one coordinate $w$ in the second summand with nonzero $D$ second derivative. Keep all other coordinates as parameters. Solve $\partial_v\phi_u=\beta$ locally for $v$ and set $R=\partial_w\phi_u$ after substitution. At fixed $\beta$,
\[
 R_w=\phi_{ww}-\phi_{wv}\phi_{vv}^{-1}\phi_{vw}.
\]
At the limiting origin with $\beta=0$ the solution stays at zero for all $u$, the mixed block vanishes and $\partial_u R_w\ne0$ by the choice of $w$. The implicit function theorem gives a fixed product neighborhood on which this derivative has constant sign and magnitude bounded below. In particular the inverse is available on a larger box even if the original cutoff does not contain the solution. More precisely, the implicit function theorem with the frame, pinned outputs and $u$ as parameters first gives a common inverse chart for $(v,w)\mapsto(\beta,w)$ near the limiting point. Shrink the parameter and coordinate boxes until $|\partial_u R_w|\ge c>0$ and both Jacobians are bounded. Only then choose $r$ small enough for the rescaled cutoff to lie in these boxes. For $|\beta/r|\le1$ the inverse is defined throughout the resulting product box, even for values of $u$ where it lies outside the cutoff.

For $z=y/r$ put $\psi_u(z)=\phi_u(rz)/r^2$. On a fixed bounded box the joint measure in $(z,u)$ of $|\nabla_z\psi_u|\le s$ is $O(s^{4+1/3})$ for $0<s<1$. Indeed change the four scaled $v$ coordinates to $\beta/r$ with bounded Jacobian and inverse, gaining $O(s^4)$. The remaining test is $|R/r|\le s$ in $(w/r,u)$, with $\beta/r$ held fixed. Indeed, writing $\omega=w/r$, one has $\partial_u\partial_\omega[R(r\omega,u)/r]=\partial_u R_w(r\omega,u)$, bounded away from zero. For two values of $u$ separated by $\rho$, the common allowed length in $w/r$ is at most $C\min(1,s/\rho)$ by subtraction and monotonicity. Integrating this overlap and applying Cauchy--Schwarz bounds the area by $C\sqrt{s(1+|\log s|)}\lesssim s^{1/3}$.

For clarity, this sublevel estimate implies an integrable angular average in the two-dimensional Fourier integral. Partition the fixed $z$ box smoothly into cubes of side $\lambda^{-1/2}$ for $\lambda\ge1$. On each rescaled cube derivatives of order at least two of $\lambda\psi_u$ are bounded. Repeated integration by parts in the center gradient direction thus bounds its contribution by its volume times $C_N(1+\sqrt\lambda|\nabla\psi_u|)^{-N}$, using any point in the cube since the scaled gradient varies by $O(1)$. Summing with bounded overlap, integrating in $u$ and using dyadic gradient shells gives $O(\lambda^{-(4+1/3)/2})$ for the integral of absolute Fourier amplitudes. The bound also holds for the opposite sign. The decay is $\lambda^{-13/6}$. The Jacobian leaves $\int_1^\infty\lambda^{-7/6}\,d\lambda<\infty$ in coordinates $(\pm\lambda,\pm\lambda u)$. Away from this cone rank six suffices. Fourier inversion as in Sec.~S9 now yields $O(\tau^2)$, uniformly on a neighborhood of the limiting frame. A finite subcover concludes the proof.

\emph{The remaining pair of constraints in four dimensions.} We now remove the logarithm left by Eq.~\eqref{frac} for $d=4,q=2$. Use $A,t$ as above with two primary outputs. At $t=0$ four independent derivatives suffice. At $t=2$ take a Hermitian basis of $W$ and use the two imaginary parts as primary. Rank at least five in any given stationary direction suffices on its neighborhood by Sec.~S9. At rank four the corresponding $D$ must again be balanced, with $K\subset T_0$: otherwise the full rank is at least ten or projection modulo $K$ costs at most one dimension. The other orthogonal generator $P$ is traceless on each block. Its quadratic form on $K$ is nonzero by the same weight calculation. In the preceding angular argument take four invertible directions for $D$ and $w\in K$ with nonzero $P$ second derivative, now using $D+uP$. The mixed derivative is again nonzero. A finite angular cover gives the required bound.

At $t=1$ take $D$ Hermitian and the second normal $P+iQ$ orthogonal to $D$, with $P,Q$ Hermitian. Pin three outputs, the imaginary one against $D$ and both outputs against $P+iQ$. The remaining function $g=\operatorname{Re}\Tr(DU)$ is stationary at the limiting origin. Its restricted Hessian has rank at least two. We need only a bound $O(h)$ in three free coordinates on a fixed local box, because the extra primary coordinate contributes $O(h/r)$ and $(h/r)(h/r^3)=\tau^2$. If the rank is at least three this follows by the scalar Fourier estimate of Sec.~S9 on a fixed small box.

At rank two the same rank count forces $D=\operatorname{diag}(I_2,-I_2)$ after rescaling and conjugating, with $K$ in the tangent kernel of the primary outputs. Thus $P,Q$ are traceless on each diagonal block and have no off-block entries. After imposing the $D$ condition, the quadratic form on the two traceless blocks is proportional to the difference of their Euclidean squared norms. The restriction from six to four coordinates has rank two only if the two normals span a totally isotropic plane for that difference form. Indeed the radical of the restriction is its tangent space intersected with the image of the normal plane under the sign change of the second block, and has dimension two. The projections of this normal plane are therefore isometric. Independent unitary changes of basis, implementing rotations of the Pauli coordinates, make it $\{\operatorname{diag}(B,B):B\in\operatorname{span}_{\mathbb R}(\sigma_x,\sigma_y)\}$.

In the Hessian kernel take $H=\left(\begin{smallmatrix}V&Z\\Z^\dagger&-V\end{smallmatrix}\right)$ with $V$ in that Pauli plane. On the zero primary slice write $X(l)=lH+l^2Y+O(l^3)$ in exponential coordinates. Then
\[
 i\Tr[(P-iQ)Y]=\tfrac12\Tr[(P-iQ)H^2].
\]
Write $P=\operatorname{diag}(P_0,P_0)$ and $Q=\operatorname{diag}(Q_0,Q_0)$. We only need $P_0,Q_0$ to span the Pauli plane $\mathcal P_0$ over $\mathbb R$. In particular, we do not change the relative weights in the complex normal $P+iQ$. Set $Z=I+\sigma_x$. Since $V^2$ is scalar and $ZZ^\dagger=Z^\dagger Z=2(I+\sigma_x)$, the right side is $2\Tr[(P_0-iQ_0)\sigma_x]$, nonzero and independent of $V$. Let $T$ be the orthogonal projection of $Y_{11}+Y_{22}$ onto $\mathcal P_0$. The real-linear map
\[
 T\longmapsto \Tr(Q_0T)+i\Tr(P_0T)
\]
is invertible from $\mathcal P_0$ onto $\C$ by independence of the two trace functionals. Thus $T$ is fixed and nonzero. In $\operatorname{Re}\Tr(D e^{iX(l)})$ the pure cubic term from $H^3$ has zero real part. The remaining cubic coefficient is
\[
 -\tfrac12\Tr[D(HY+YH)]=-\Tr(VT).
\]
Taking $V=T$ gives $-\Tr(T^2)<0$, independently of the tangential acceleration. For example, with $P_0=\sigma_x$ and $Q_0=\sigma_y$ one gets $T=2\sigma_y$. Choosing $V=\sigma_y$ in that example gives coefficient $-4$ with the ordinary trace.

Split off the two nondegenerate variables, keeping a coordinate $w$ along this $H$ and all other coordinates as parameters. Explicitly solve the two critical equations by the implicit function theorem and diagonalize the nonsingular quadratic Taylor remainder by smooth local congruence. This change has bounded Jacobian and inverse. The remaining term $c(w)$ retains a third derivative bounded away from zero, since at the limiting point the critical adjustment has zero first derivative along the kernel. These properties persist under small changes of frame and pinned outputs. In the definite case the sublevel area of $\pm(u^2+v^2)+c(w)$ is $O(h)$. In the indefinite case use coordinates with product $uv$. Its sublevel area in a fixed box is at most $Ch[1+\log_+(1/|c(w)|)]$, by integrating first in $v$ and cutting off $|u|$ below a constant times $|c|$ if $|c|>2h$. For $|c|\le2h$ use $O(h(1+|\log h|))$. The bound integrates to $O(h)$ since $|\{w:|c(w)|\le s\}|=O(s^{1/3})$, by third divided differences at four separated points of the sublevel set. This completes the uniform estimate, including the case of normals converging to the exceptional pencil.

\hypertarget{proof11}{}\section*{S11. Exchange of classical and quantum memory}
Let $A_0=r/h$, $B_k=r^{-m}A_0^{d^2-k}$ (the $B$ of the Letter), and $\Delta_k=\min_{j\in\mathcal J_d}|j-k|$. For all $k<d^2$,
\begin{equation}
 \frac{A_0}{F[1+\log(1/h)]}\lesssim_d\frac{L_k}{L_{k+1}}\lesssim_d A_0F .
 \label{exchange}
\end{equation}
For $h=r^a$, $a\ge1$, it follows that
\begin{equation}
 \min\{a-1,1\}\le E_{d,k}(a)-E_{d,k+1}(a)\le a-1+(a-2)_+ .
 \label{exchangeexp}
\end{equation}
These bounds are sharp. For $d=3$ take $k=6$ and $8$, respectively. For $a\le2$ both coincide. Thus even a single level has a strictly positive leading value for every fixed $a>1$.

The two constructions proving Eq.~\eqref{exchange} are in End Matter B. For the upper ratio, a unit-norm matrix $X$ splits as $H_1+iH_2$ with Hermitian parts whose squared norms sum to one. Normalizing the longer part gives the stated overlap, and both parts are traceless when $X$ is. For the lower ratio take a closed piece of volume at least $V_k/2$. In the intersection test the phase multiplying $U'$ can be arbitrary: both normal components have modulus at most $h$. Subtracting them after phase alignment bounds the normal component of $(e^{i(t-t')H}-I)U$ by $2h$. This avoids any assumption that one phase convention is preserved under translation.

\emph{Sharp global cost.} Iterating the removal construction from a larger Jordan dimension, or using Sec.~S9 from a smaller one, gives
\begin{equation}
 B_k F^{{\bf1}_{k\notin\mathcal J_d}}\lesssim_d L_k\lesssim_d B_k F^{\Delta_k}.
 \label{distancebound}
\end{equation}
The lower bound follows from Sec.~S8. In particular $\Delta_k=1$ fixes the cost within constant factors. For $k\le d$ use scalar partitions. Above $d$, the dimensions $b^2+d-b$ for $1\le b\le d$ are all feasible by a full block and scalar singletons. Gaps in this sequence have length $2b$ to the next dimension, so the nearest distance is at most $d-2$ except possibly at the midpoint of the last interval. This midpoint is $d^2-d+1$, handled by Sec.~S10 for $d\ge3$ and by the three-dimensional real symmetric space for $d=2$. Consequently
\begin{equation}
 \max_{1\le k\le d^2}\frac{L_k}{B_k}\asymp_d F^{d-2},\qquad
 0\le E_{d,k}(a)-[k-1+a(d^2-k)]\le(d-2)(a-2)_+ .
 \label{maxcost}
\end{equation}
The midpoint attains the first upper bound up to constants and the second at exponent level. No exact finite-precision maximizer is asserted. Taking the small-error exponent first, if $k/d^2\to\rho$ then $E_{d,k}(a)/d^2\to\rho+(1-\rho)a$ for fixed $a$. The error relative to the affine expression at the actual ratio $k/d^2$ is $O_a(1/d)$ uniformly over $k$. For $a>2$ this order cannot be improved uniformly.

\pdfbookmark[1]{IV. Computing the exponents}{part12}
\hypertarget{proof12}{}\section*{S12. An effective exponent formula in arbitrary dimension}
For each fixed $d,k$ the following procedure determines a continuous piecewise affine function $E_{d,k}(a)$ with finitely many rational breakpoints and rational coefficients on $1\le a<\infty$. For either error test,
\begin{equation}
 \lim_{r\downarrow0}\frac{\log L_k(r-r^a,r^{2a})}{\log(1/r)}
 = E_{d,k}(a).
 \label{exponent}
\end{equation}
The arguments are failure and conditional error, and $E_{d,k}=E_k$ in the Letter. In particular, the function equals $k-1+aq$ for $1\le a\le2$ and for all $a$ in the Jordan case. In the range of Eq.~\eqref{curved} add $\gamma_q(a-2)_+$ to that affine function. The procedure below also determines the exponent outside those ranges. It can be expensive and does not assert constant-factor asymptotics from the exponent alone.

\emph{Step 1. Replace covers by volumes at logarithmic cost.} Haar invariance and Sec.~S5 imply
\begin{equation}
 V_k^{-1}\lesssim_d L_k\lesssim_d V_k^{-1}(1+\log(1/h)).
 \label{randomcover}
\end{equation}
Indeed choose a piece of measure at least $V_k/2$ and take independent Haar left translates. An $h$-net has at most $C_d h^{-m}$ points. The union bound on missed points after $N$ translates is at most $C_d h^{-m}\exp(-NV_k/2)$. Once the net is covered, enlarging both radii by a fixed factor covers the group by phase alignment. Equation~\eqref{tube} and refinement finish the proof. For later use, decreasing $h$ to $h'\le h$ at fixed $r$ costs at most $C_d(h/h')^{2q}$ in the covering count. In Sec.~S5 only the residual box subdivision grows, and $z$ belongs to a complex $q$-space. In particular $E$ wherever it exists is nondecreasing and $2q$-Lipschitz.

\emph{Step 2. Compute a semialgebraic substitute for volume.} Use a real basis of Hermitian matrices with rational real and imaginary parts and write $X=X(x)$ in these $n$ coordinates. In a fixed small box use the Cayley chart $U=(I+iX)(I-iX)^{-1}$. For each rank-$k$ Hermitian projector $P$ on matrix space take the set $S_n(P)$ cut out by
\[
 |X|\le r,\qquad |(1-P)U|\le h .
\]
The parameters $r,h$ are implicit. All conditions are polynomial after clearing positive denominators. The supremal $n$-volume is comparable to $rV_k$: the chart is a local diffeomorphism with bounded positive Haar density, and the phase interval argument of Sec.~S6 applies in both directions using constant radius changes. Frames and centers need no extra search since a left translation acts unitarily on matrix space.

Recursively, $S_{j-1}(P,t_n,\ldots,t_j)$ consists of base points whose last-coordinate fiber in $S_j$ contains an open interval of length $t_j>0$. This is a first-order formula over the reals. With $T$ a rational upper bound larger than all box side lengths, compute
\begin{equation}
 A(r,h)=\sup\left\{\prod_{j=1}^n t_j:\ 0<t_j<T,\ P^2=P=P^\dagger,\ \Tr P=k,\ S_0\ne\varnothing\right\}.
 \label{alg}
\end{equation}
Here $S_0$ is a subset of the one-point zero-dimensional space. Real quantifier elimination~\cite{Basu} applies directly to the predicate $A(r,h)>z$ by using product $>z$. We claim
\begin{equation}
 A\lesssim_d rV_k\lesssim_d A(1+\log(1/h))^n .
 \label{compareA}
\end{equation}
The first inequality follows by successive integration. The intervals may move with the base point, so this argument does not assert that the original set contains a Cartesian box of those side lengths. For the second, after quantifier elimination each one-dimensional fiber is a union of boundedly many intervals and points, uniformly in all parameters: count real roots of the fixed list of polynomials, ignoring identically zero ones. Thus its length is at most a constant times its longest interval. Bin that length scale dyadically from $T$ to $h^{n+1}$. The integral is bounded by a constant times the sum of $t_j\operatorname{vol}_{j-1}(S_{j-1})$ over the bin lower endpoints (or half those endpoints), plus $O_d(h^{n+1})$ for the tail. Iterating gives at most $O_d((1+\log(1/h))^n)$ products bounded by $A$. Tail errors are absorbed since a plane containing $I$ admits an entire box of side $c_d h$ and hence $A\gtrsim_d h^n$. This construction avoids assuming that the volume itself is semialgebraic.

\emph{Step 3. Read the exponents from finitely many lines.} In the quantifier-free predicate substitute $h=r^a$, $z=r^b$. For every polynomial, order its monomials by the affine weights $i+aj+b\ell$ of $r^i h^j z^\ell$. On every cell of the finite rational line arrangement of pairwise equalities, including edges and vertices, the eventual sign is the sign of the first noncanceling group of coefficients, or zero if all cancel. Evaluate the Boolean predicate with those signs. For each $a$ put
\[
 b_*(a)=\inf\{b:\ \text{the cell at }(a,b)\text{ gives true}\},\qquad
 \boxed{E_{d,k}(a)=b_*(a)-1}.
\]
Indeed the true set in each vertical line is an upper ray up to its endpoint, by monotonicity in $z$ and the polynomial bounds on $A$. Testing just below and above its endpoint squeezes $\log A/\log r$ to $b_*$. Equations~\eqref{randomcover} and \eqref{compareA} give the subtraction of one for the phase. The finite arrangement gives piecewise rational-affine dependence, and Step 1 gives continuity and the same limit for $h=r^{a+o(1)}$ with finite $a$. For still smaller $h$, Eqs.~\eqref{randomcover}--\eqref{compareA} remain a two-parameter estimate up to powers of the logarithm.

\emph{Uniform two-scale version.} In fact the same finite function works up to polylogarithms without fixing a power path. Write $x=\log(1/r)$, $y=\log(1/h)$, $y\ge x$, and $H(x,y)=x E_{d,k}(y/x)$. For $x$ sufficiently large,
\begin{equation}
 H(x,y)-n\log(1+y)-O_d(1)
 \ \le\ \log L_k\ \le\ H(x,y)+\log(1+y)+O_d(1).
\end{equation}
To see uniformity, combine repeated monomials and write the weights in logarithmic coordinates as $ix+jy+\ell w$ for $z=e^{-w}$. Choose a fixed $D$ so large that a unique least weight separated by $D$ dominates the sum of all other terms in each nonzero polynomial, by the finite coefficient list. First increase $y$ to $y'$ by a bounded amount to avoid all strips $|\Delta i\,x+\Delta j\,y'|\le D$ from pairs with $\Delta\ell=0$. Each forbidden interval has bounded length when $\Delta j\ne0$, and the others are absent for large $x$. Next choose $w$ just above and just below $x b_*(y'/x)$, within a bounded distance on either side, avoiding the remaining strips by the same interval argument. At each test point the actual signs agree with the eventual signs along its ray. The two tests imply
\[
 -\log A(e^{-x},e^{-y'})=x+H(x,y')+O_d(1).
\]
Equations~\eqref{randomcover} and \eqref{compareA} give the stated inequalities at $y'$. Refinement and monotonicity of the geometric covering count change $\log L_k$ by only $O_d(1)$ on moving back to $y$. The same holds for $H$ by the Lipschitz estimate. Thus even paths with $y/x\to\infty$ are controlled at logarithmic accuracy.

\emph{Example of the exponents.} For qutrits at $h=r^3$ the nine exponents from Sec.~S9 are
\[
\begin{array}{c|rrrrrrrrr}
 k&1&2&3&4&5&6&7&8&9\\ \hline
 E_{3,k}(3)&24&22&20&18&16&14&13&11&8
\end{array}
\]
The cost in classical bits is this entry times $\log_2(1/r)$ up to a bounded additive term. In particular the steps from six to seven and from eight to nine quantum dimensions save different numbers of classical bits even to leading order.

\end{document}